\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{array,booktabs,longtable,graphicx}
\usepackage[margin=28mm,headheight=15pt,headsep=14pt,footskip=26pt]{geometry}
\usepackage{microtype}
\usepackage{enumitem,tabularx,fancyvrb,etoolbox}
\AtBeginEnvironment{verbatim}{\fontsize{8}{9.4}\selectfont}
\setlist[enumerate]{leftmargin=*,itemsep=.28em}
\setlist[itemize]{leftmargin=*,itemsep=.28em}

\usepackage{xcolor}
\definecolor{paperblue}{RGB}{18,67,98}
\usepackage[unicode,colorlinks=true,linkcolor=paperblue,urlcolor=paperblue,citecolor=paperblue,bookmarksnumbered=true,pdfauthor={Li Haoye}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\author{Li Haoye}
\date{}
\title[Hurwitz generation in type \(E_8\)]{Hurwitz generation of all\\finite simple groups of type \(E_8\)}
\hypersetup{pdfdisplaydoctitle=true,pdftitle={Hurwitz generation of all finite simple groups of type E8}} 
\begin{document}
\begin{abstract}
We prove that the split finite group of type \(E_8\) is a Hurwitz
group over every finite field. Compression by a seven-term sum gives
absolute irreducibility on the adjoint module. Word traces of the
same pair and exclusions of local subgroups identify its image.
We use root groups in small characteristic, exterior cubes in
dimension nine, and two-step deformations of a half-spin module.
Descent in the last case takes place on a quotient by conjugation
directions. Below the final field-size bound the proof separates
eight cubic fields, 2585 direct prime-field tests and ten families
controlled by integral norms and degree bounds.
\end{abstract}
\maketitle
\section{Recognition on the adjoint module}\label{sec:recognition}

A finite group is the full group of holomorphic automorphisms of a
compact Riemann surface of some genus \(g\ge2\) attaining the bound
\(84(g-1)\) if and only if it has generators of orders two and three
whose product has order seven. Indeed, equality forces the sphere
with branch indices \(2,3,7\) as quotient. Conversely the corresponding
regular cover has the required genus by Riemann--Hurwitz, and the bound
rules out any larger automorphism group. We address this question for
the split groups of type \(E_8\).

\begin{theorem}\label{main}For every prime \(p\) and \(f\ge1\), put \(q=p^f\).
There are \(X,Y\in G=E_8(q)\) with
\[
 |X|=2,\quad |Y|=3,\quad |XY|=7,\quad \langle X,Y\rangle=G .
\]
\end{theorem}

Pierro's admissibility analysis \cite[\S5, Tables 11--13]{pierro}
constrains the possible classes. For example the class \(7H\) off
characteristic seven has multiplicities \(38,35^6\), where a superscript
denotes repetition. Rationality tests on \(7D,7E,7F\) must allow
inversion, since the Weyl group contains \(-1\).
Our proof constructs actual pairs and is independent of completeness
of this preliminary sieve. We use the irreducible-subgroup theorem of
Liebeck and Seitz \cite{ls} to turn certificates on a small part of
the adjoint module into a generation criterion. The extra work lies
in finding deformations which retain the three orders, descend to
the required field and avoid the bad parameters simultaneously.

Here is a guide in order of application. Small characteristics use
two polynomial families (\S\ref{small}). When \(q\equiv1\bmod3\)
and \(p\ge5\) a root-group product suffices (\S\ref{split}).
A curve gives an independent large-field argument (\S\ref{curve}).
The remaining fields have odd exponent. We use half-spin modules
(\S\ref{spin}), exterior cubes in dimension nine (\S\ref{nine}),
and descent modulo conjugation (\S\ref{switch}).
Sections \ref{sieve}--\ref{groups} dispose of the finite remainder.
Section \ref{end} proves that the cases exhaust all prime powers.

Write \(P=XY,\ H=\langle X,Y\rangle\), and let \(L\) be the
248-dimensional adjoint module. The Cartan determinant is one. The
root and weight lattices coincide, so the simply connected group and
the adjoint group agree. Inner twists of the entire pair are removed
by Lang's theorem \cite{lang}. Matrices act on columns, the rightmost
factor acting first. Once \(X^2=Y^3=P^7=1\), triviality of one of
these three elements forces triviality of all three. Also \(H\)
is perfect, since the image of \(P\) in the abelianization has order
dividing both six and seven.

\begin{lemma}\label{rec}Suppose \(X,Y\in G\) satisfy these relations,
\(L\) is absolutely irreducible for \(H\), and the traces of words
generate \(\mathbb F_q\). In characteristic three suppose also that
\(H\) lies in no Thompson subgroup. Then \(H=G\).\end{lemma}
\begin{proof}
A maximal proper overgroup would also act absolutely irreducibly.
Apply \cite[Corollary 2, Table 1.1 with its starred notes, and \S5]{ls}.
In the almost simple cases perfectness puts \(H\) inside the simple
socle, since the outer automorphism group is soluble. A proper subfield
copy is conjugate over the closure to the standard one by Lang's theorem
and absence of graph automorphisms. All its traces lie in the smaller
field. A copy over the whole field cannot be proper by order.
Neither \(5^3.\mathrm L_3(5)\) nor the characteristic-two candidate
\(\mathrm L_4(5)\) has order divisible by seven. The Tits group in
characteristic three likewise has no factor seven. The Thompson
possibility in characteristic three is excluded by hypothesis.

The remaining local group \(K=2^{5+10}.\mathrm L_5(2)\) occurs only
in odd characteristic. Its order divides
\(M=2^{15}|\mathrm{GL}_5(2)|=327659028480\).
Let \(A\) be the subgroup of elements of square one in the centre
of its normal 2-group. It is nontrivial and normal in \(K\).
The character spaces for \(A\) form a transitive \(H\)-set by
irreducibility. A single character would make \(A\) scalar, impossible
in a faithful action preserving a nonzero bracket. The permutation
action of \(K\) therefore factors through, and is faithful on, the
simple quotient. The number of spaces divides 248. If less than
31 it is at most eight, too small for this faithful action.
Consequently it is divisible by 31, so the image of \(H\) in
\(\mathrm L_5(2)\) contains an element of order 31. This element is
irreducible on the binary five-space, as two has order five modulo 31.
There are no common fixed vectors there or on the dual. The three
individual fixed dimensions are at least \(3,1,2\), by square-zero
nilpotence and the orbit lengths two and three on nontrivial third
and seventh roots. This contradicts Scott's inequality \cite{scott}.
\end{proof}

\begin{lemma}\label{comp}For a nondegenerate invariant symmetric form
\(B\), put \(J=\sum_{i=0}^6P^i,\ U=JL\). If a self-adjoint group
algebra element \(A\) gives a one-dimensional kernel
\(\ker(JA|_U)=\langle v\rangle\) and \(Hv\) spans \(L\), then \(L\)
is absolutely irreducible.
\end{lemma}
\begin{proof}
On \(U\) use \(B_J(Ja,Jb)=B(a,Jb)\), well defined and nondegenerate
since \(\ker J=U^\perp\). The compression is self-adjoint. After
scalar extension any proper submodule \(W\) misses \(v\), so the
compression maps \(JW\) bijectively to itself. Hence \(v\) is
orthogonal to \(JW\) for \(B_J\), equivalently to \(W\) for \(B\).
Cyclicity gives \(W=0\). This works even if \(J^2=0\).
\end{proof}
In the conventions of \S\ref{roots} one may take the Cartan matrix
on simple coroots, pair opposite root vectors with coefficient \(-1\),
and make all other weight spaces of nonzero weight sum orthogonal.
Invariance follows in characteristic zero from the bracket and
survives reduction by the integral root-string formulas. The determinant
is a unit even when the Killing form degenerates.

\section{Powers of two and three}\label{small}
We prove the theorem in characteristics two and three. Here \(Z=XY\).
\subsection{A loss independent of the embedding}
In characteristic three a uniform bound on traces suffices to exclude
the Thompson group. Over an algebraically closed field there are at
most \(k\) simple modules for a finite group with \(k\) conjugacy
classes. Indeed the algebra modulo the linear span of commutators
has dimension at most \(k\) and maps onto the analogous quotient of
its semisimple quotient. Each matrix factor contributes one dimension
by the matrix-unit commutators and the trace. Thus at most \(k^2\)
traces occur across all irreducibles and group elements.
By \cite{atlas,gap},
\[
|\mathrm{Th}|=90745943887872000,\qquad k(\mathrm{Th})=48.
\]
Any overgroup of our absolutely irreducible group is irreducible, so
a word trace injective in the parameter costs at most 2304 parameters
over all Thompson embeddings.
\subsection{Recovering the matrix algebra}
Since \(7=1\) here,
\[
\Pi=\sum_{i=0}^6 Z^i,\qquad \Pi^2=\Pi,\qquad \operatorname{im}\Pi=\ker(Z-I).
\]
Along a polynomial family both complementary ranks are lower
semicontinuous with constant sum, hence constant. At our base points
the rank is 38. Write \(\Pi=DU,\ UD=I_{38}\).
For \(c\) in the ordered list
\(\mathcal C=(\varnothing,0,1,00,01,10,11,011,001,101,110)\) set
\[
w_c=Y\left(\prod_{i=1}^{|c|}XY^{1+c_i}\right)X,\qquad K_c=Uw_cD.
\]
Suppose the rows of \(U\) and columns of \(D\) span under right
and left word multiplication, respectively, and the \(K_c\) generate
the full unital matrix algebra. Then
\[
DK_{c_1}\cdots K_{c_j}U=\Pi w_{c_1}\Pi\cdots w_{c_j}\Pi
\]
including the empty product gives every \(DMU\). Choosing matrix
units for \(M\) and multiplying on both sides gives spanning outer
products, even after scalar extension.

A finite test for the compressed algebra uses
\[
J=\sum_{c\in\mathcal C}\alpha_cK_c-\lambda I_{38}
\]
of rank 37 with cyclic left and right kernels under the compressed
generators. Its adjugate is a nonzero outer product of the two kernel
generators and belongs to the unital algebra by Cayley--Hamilton.
This requires no simplicity of the eigenvalue zero.

Alternatively start at the identity, right multiply by the eleven
generators, flatten products and retain a basis cumulatively. Start
the other two tests with the rows and columns of \(\Pi\), adjoining
images by both generators. At \(t=0\) in characteristic two and
\(t=1\) in characteristic three the first full layers for rows,
columns and compressed algebra are \(4,5,6\), with dimensions
\(248,248,1444\). Successive algebra dimensions are
\(1,5,19,69,247,881,1444\).

If \(X,Y\) have degree at most \(d\), \(\Pi\) at most \(e\), and
\(w_c\) at most \(b\), a polynomial \(F\) nonzero at the base point
suffices for all three tests, with
\[
\deg F\le248(2e+9d)+1444\big(e+6(e+b)\big),
\]
Indeed take two spanning determinants using words of length four
and five at most. For the third use the full products on the right
of the sandwich identity, selecting a maximal minor of their
flattenings. The map \(M\mapsto DMU\) is injective. Thus these
products have independent specializations and lie in the
1444-dimensional algebra \(\Pi\operatorname{End}(L)\Pi\).
The entry degrees are bounded by \(e+4d,e+5d,e+6(e+b)\).
No parameter-dependent basis division is needed.
\subsection{Root products and trace identities}\label{roots}
\subsubsection{Integral calculation}
Use squared length two and diagram edges \(13,24,34,45,56,67,78\).
Order the 240 roots lexicographically by signed simple-root
coordinates, numbered from 0, followed by the eight simple coroots.
Start with the simple roots and append \(s+\alpha_j\) whenever
\((s,\alpha_j)=-1\), then include negatives. Opposite indices sum to
239. With \(h_r=\sum r_jh_j\), take the bimultiplicative sign
\[
\epsilon(r,s)=(-1)^{\sum_j r_js_j-\sum_{j<k,\ j\sim k}r_ks_j}.
\]
Its exponent symmetrizes modulo two to the lattice pairing and
\(\epsilon(r,r)=-1\). The bracket at a root sum is
\(\epsilon(r,s)e_{r+s}\), and at an opposite pair it is \(-h_r\).
For the root of index \(i\), the adjoint action of \(u_i(a)\) is
\[
\begin{aligned} e_s&\longmapsto e_s+a\epsilon(r,s)e_{r+s}&& (r+s\text{  is a root}),\\ e_{-r}&\longmapsto e_{-r}-a h_r+a^2e_r,\\ h&\longmapsto h-a\,r(h)e_r&& (h\text{ in Cartan subspaces}), \end{aligned}
\]
with other root columns fixed. The quadratic term is the integral
divided power since the double bracket is \(2e_r\).
For coefficient matrices compute
\[
[AB]_k=\sum_{i+j=k}A_i B_j,
\]
removing only trailing zero matrices. Use exact pivot reduction
throughout, adjoining images of independent columns for spans and
transposing for the dual. All products below use root elements and
torus elements defined over the indicated field.

\subsubsection{The binary family}
Write \([A]\) for the ordered product of \(u_i(1)\) over a list.
\begin{verbatim}
B  = 0 13 80 87
C  = 239 226 159 152
A0 = 98 104 113 118
U  = 12 122 12 79 28 31 38 51 58 163 58 65 60 61 90 94 95
     101 103 106 107 108 6 17 19 21 32 45 83 85 86 2 4 25
T  = 124 150 161 167 172 179 181 186 193 195 199 200 203 205
     209 213 217 218 221 222 223 225 228 231 233 234 239 238
\end{verbatim}
Here \(U\) is a list, unrelated to the row matrix. Put
\[
X_0=[U]^{-1}[A0][U][B],\qquad Y=[B][C],\qquad R=[T]^{-1},\qquad X(t)=R\,u_1(t)R^{-1}X_0.
\]
In matrix units
\[
u_1(t)=I+t\big(u_1(1)+I+E_{1,238}\big)+t^2E_{1,238}.
\]
Convolving coefficients over \(\mathbb F_2\) gives
\[
X(t)^2=Y^3=Z(t)^7=I,\qquad \deg \Pi=2,
\]
checking the square through degree four and the seventh power through
degree fourteen. The fixed dimensions at zero are \(128,80,38\).
For traces alone read bits 0 and 1 as \(XY,XY^2\), without end letters.
The same convolution gives
\[
a=\operatorname{tr}_L(0011)=1+t+t^2,\qquad b=\operatorname{tr}_L(001011)=t+t^3.
\]
Thus \(t=1+b/(a+1)\) off \(0,1\), including a generator of the
four-element field. At zero the base-point computation proves the
theorem for \(q=2\). An independent check is the sum of these words,
starting with the identity:
\begin{verbatim}
1   x   y   xyxyxyyxyyxyyxyy   xyxyyxyyxy   xyyxyxyxyxyy
\end{verbatim}
It has rank 247. The two kernels span at layer 17, with last three
dimensions \(196,234,248\) and \(189,227,248\), giving the same
adjugate proof on the original module.

\subsubsection{The ternary family}
Use
\[
n_i=u_i(1)u_{239-i}(1)u_i(1),\qquad n[i_1,\ldots,i_h]=n_{i_1}\cdots n_{i_h}.
\]
The signs follow from the negative coroot convention. Let \(d\)
fix the Cartan space and act on \(s\) by
\((-1)^{s_1+s_2+s_3+s_4+s_5+s_7}\), a root lattice character. Set
\[
X_0=n[0,13,80,87]d,\qquad Y_0=n[181,57,5,108,161,40].
\]
Use ordered root products with the following parameters.
\begin{center}\small\begin{tabular}{ccc}\toprule
Product & Root indices & Parameters\\\midrule
A & 22, 30, 33, 66, 168, 196, 201, 223 & \(t,\ t,\ -t,\ t,\ t,\ -t,\ t,\ -t\)\\
B & 31, 95, 98, 139, 202 & \(-t^2,\ t^2,\ -t^2,\ t^2,\ -t^2\)\\
\bottomrule\end{tabular}\end{center}
\[
X(t)=A(t)B(t)X_0,\qquad Y(t)=u_{86}(t)Y_0,\qquad Z(t)=X(t)Y(t).
\]
Convolution now over \(\mathbb F_3\) gives
\[
\begin{aligned} X^2&=Y^3=Z^7=I,\qquad \Pi^2=\Pi,\\ (\deg X,\deg Y,\deg Z,\deg \Pi)&=(4,2,4,6),\\ \operatorname{tr}_L(XYXYY)&=t^3-1. \end{aligned}
\]
Left multiplication letter by letter gives the cyclic permutation
\(YYXYX\) in the trace. Frobenius is bijective, so the trace is
injective in \(t\) and generates its field. The fixed dimensions
at one are \(120,84,38\).

\subsection{One parameter in all large extensions}
The union over proper subfields satisfies
\[
\#\bigcup_{K\subsetneq\mathbb F_q}K\ \le\sum_{i=1}^{\lfloor f/2\rfloor}p^i<2\sqrt q,
\]
In characteristic two \(d=2,\ b=8,\ e=12\) suffice since \(Y\) is
constant and each compressed word contains at most four copies of \(X\).
\[
\deg F\le248(20+22)+1444(12+6\cdot20)=201024.
\]
For \(f\ge18\) there remain at least
\[
q-2\sqrt q-201024\ \ge\ 262144-1024-201024=60096
\]
parameters with full trace field and irreducibility. In characteristic
three \(d=4,\ e=6,\ b=30\) suffice by counting at most four \(X\)'s
and seven \(Y\)'s. Thus
\[
\deg F\le248(22+26)+1444(6+6\cdot36)=332472.
\]
For \(f\ge12\) the number remaining after also excluding Thompson is at least
\[
q-2\sqrt q-332472-2304\ \ge\ 531441-1458-332472-2304=195207
\]
Lemma~\ref{rec} applies in both cases.
\subsection{Finite certificates}
Each row gives
\[
f,\ h,\ t,\ \alpha_1,\ldots,\alpha_{11},\ \lambda.
\]
Digits in base \(p\), least significant first, encode polynomial
coefficients. Here \(h\) encodes the full monic modulus of degree
\(f\). Successive multiplication by the residue \(u\) of the variable,
starting at one, first returns after \(p^f-1\) steps in every row.
This checks the field and primitivity. Use \(t=u\) except for the
first ternary row, where \(t=1\). Form \(U\) from the nonzero rows
of the reduced row echelon form of \(\Pi\), and \(D\) from its
original pivot columns. Check \(DU=\Pi,\ UD=I\), then use the eleven
coefficients in the prescribed order and subtract \(\lambda I\).

\noindent Binary certificates.
\begin{verbatim}
2 7 2 3 2 1 0 1 3 0 0 1 2 0 0
3 11 2 2 3 7 5 2 1 1 5 2 4 3 0
4 19 2 10 7 1 2 3 15 4 14 8 9 10 4
5 37 2 18 3 10 6 22 19 20 12 13 4 5 12
6 67 2 20 42 5 3 46 45 55 47 32 0 13 4
7 131 2 93 7 90 72 119 26 19 11 52 113 71 3
8 285 2 99 28 99 195 168 245 226 11 187 120 28 234
9 529 2 232 79 29 329 73 211 361 237 223 0 65 200
10 1033 2 483 962 920 597 119 784 949 828 593 394 947 948
11 2053 2 1272 245 1382 486 1444 314 1713 1929 1279 698 1035 1754
12 4179 2 840 2220 1328 2210 2152 1442 2681 1872 3313 474 1077 1993
13 8219 2 7799 6303 2025 5329 6609 3013 3254 1318 4862 4095 3548 2016
14 16427 2 15194 16345 5908 12520 5056 6410 15090 2090 16144 9726 16170 15198
15 32771 2 9580 25045 1986 3372 12332 16394 24328 32230 32363 29098 7944 5733
16 65581 2 39962 39329 16750 55327 7923 23830 19075 40436 53072 19707 59960 23000
17 131081 2 123269 32688 97367 7952 98821 124968 47319 57579 114489 126053 109937 47592
18 262183 2 161635 82193 147369 140807 18445 30556 225853 66594 85394 33079 7282 213749
\end{verbatim}
\noindent Ternary certificates.
\begin{verbatim}
1 4 1 2 0 0 2 0 1 1 2 0 0 0 0
2 14 3 5 0 5 1 3 3 3 5 3 4 2 5
3 34 3 25 21 23 10 20 21 23 21 25 16 2 1
4 86 3 29 18 14 2 22 38 78 74 65 32 42 15
5 250 3 76 165 124 55 22 204 238 228 146 165 153 8
6 734 3 505 179 131 455 631 354 557 227 662 696 284 342
7 2203 3 1085 1680 1657 1125 2002 1507 900 865 439 224 862 449
8 6590 3 2645 1508 3678 3502 982 4743 1295 5981 1174 3995 3449 2905
9 19747 3 14899 2644 15721 5698 3518 4715 4934 103 793 17400 2691 1841
10 59081 3 19078 24839 8752 38865 56486 58179 13241 13542 48859 1238 30740 49700
11 177163 3 113081 79482 42128 53993 32984 41674 34428 85960 165874 17036 96638 20380
12 531656 3 374082 343744 69811 230244 96980 25312 412289 468811 12272 159733 333625 204201
\end{verbatim}
The results for all 29 rows, writing \(\mathcal A\) for the
algebra generated by \(X,Y\), are
\[
\operatorname{rank}\Pi=38,\qquad \dim(\operatorname{row}(U)\mathcal A)=248,\qquad \dim(\mathcal A\operatorname{col}(D))=248,\qquad \operatorname{rank}J=37.
\]
Both kernels of \(J\) have dimension one and span in three steps
under the compressed generators. The binary dimensions are
\(1,4,14,38\) on both sides. For the ternary rows the terminal dimension is 38 over
\(\mathbf F_{3^f}\). On restricting the span to \(\mathbf F_3\),
include the \(f\) scalar-basis multiples of each column. Its
dimension then becomes \(38f\).
For the latter rows put \(W=XYXYY\) and
\[
\begin{aligned} M&=2^{15}|\mathrm{GL}_5(2)|=327659028480,\\ N&=\operatorname{lcm}(M,|\mathrm{Th}|)=92923846541180928000. \end{aligned}
\]
Find the first monic relation \(g(W)e_0=0\) on the list
\[
e_0,\ We_0,\ W^2e_0,\ldots
\]
By independence up to this relation,
\[
W^Ne_0=e_0\quad\Longleftrightarrow\quad s^N\bmod g(s)=1.
\]
The degrees are 177 at \(q=3\), otherwise 241. Binary powering
modulo \(g\), followed by substitution, gives these zeroth entries
of \(W^Ne_0\) in order:
\[
0,\ 3,\ 25,\ 27,\ 18,\ 433,\ 957,\ 3722,\ 19347,\ 16716,\ 74039,\ 160527.
\]
None equals one. This excludes Thompson as well as the 2-local
group. The final row in each table overlaps the corresponding large
range. This completes the proof for both characteristics.

\section{A split line, including characteristic seven}\label{split}
Suppose \(p\ge5,\ q\equiv1\pmod3\). We work with an integral pair
over a primitive sixth root. Everything before specialization also
makes sense geometrically for any \(p\ge5\).
\subsection{Monomial pair and deformation}
Write \(x_r\) for a root group in \S\ref{roots}, and \(t(d)\) for
the torus element with value \(\xi^{d\cdot r}\) on root \(r\), for
a primitive sixth root \(\xi\). Put
\[
n_r=x_r(1)x_{-r}(1)x_r(1).
\]
The opposite root convention gives off-diagonal entries \(1,-1\)
in rank one. This representative interchanges the two root vectors,
fixes perpendicular root vectors and has coefficient
\(\epsilon(\pm r,s)\) on a string with pairing \(\mp1\).
With ordered products indexed as in \S\ref{roots}, put
\[
X=n[0,13,80,87]\ t(3(1,1,1,1,1,0,1,0)),
\]
\[
Y=n[181,57,5,108,161,40]\ t(2(0,0,0,2,2,1,1,0)),\qquad P=XY.
\]
The orders follow by adding the exponents around each permutation
cycle modulo six. The roots span the character lattice so the
Cartan action satisfies the same relations.

From now on \(r=\xi\). Multiply the root elements in the following
order to obtain \(g\).
\begin{center}\small\begin{tabular}{cc}\toprule
Indices & Parameters in order\\\midrule
14, 22, 30, 33, 57 & \(3rs,\ -6rs,\ 3rs,\ -3rs,\ 3s\)\\
193, 196, 201, 223, 224 & \(3s,\ -3rs,\ 3rs,\ 6rs,\ 3rs\)\\
97, 137 & \((12-15r)s^2,\ (-12+15r)s^2\)\\
\bottomrule\end{tabular}\end{center}
\[
X_s=gX,\qquad Y_s=Y.
\]
Multiply in \(\mathbb Z[r,s]\) with \(r^2=r-1\), using all coefficients
including the quadratic opposite-root column. The identities are
\[
X_s^2=Y^3=(X_sY)^7=I,\quad\deg X_s=4,\quad \operatorname{tr}(X_sYX_sY^2)=-1+216(1+r)s^3.
\]
The constant nonidentity \(Y\) ensures exact orders.
One way to find the direction is to grade by the \(P\)-fixed
coroot vector \((3,2,5,6,5,3,2,0)\). Among roots positive for both
it and its \(X\)-image there are 35 of grade one and seven of
grade two. Imposing zero orbit sum at grade one in the negative
eigenspace of \(X\) and cancelling the grade-two error gives the
displayed deformation. Only the polynomial identities are needed.

\subsection{Trace and ground field}
Write \(X,P\) also for the deformed matrices. The word \(xyxyy\)
has trace
\[
\tau=-1+216(1+r)s^3
\]
This cubic is nonconstant. Each proper-subfield value therefore
costs at most three parameters.

\subsection{The image of the seven-term sum}
Away from seven, \(n=\dim U=38\) by the monomial calculation and
constancy of the ranks of the spectral projectors. The root vector
\(v=e_{93}\) is fixed identically by \(P\), so \(Jv=7v\).
At seven \(J=(P-I)^6\) has rank at most
\(\lfloor248/7\rfloor=35\), each block of length seven contributing
one. Take \(n=35,\ v=Je_0\) there and verify rank \(n\) separately.
\subsection{From one certificate to a whole characteristic}
For \(n+1\) words in \(x,y\) with at most twelve \(x\)'s, put
\(S_i=w_i+w_i^{-1}\). Select \(n\) independent rows of the matrix
with columns \(JS_iv\). Its signed maximal minors give a relation
\(c\) on all rows, since all columns lie in \(U\). Put
\[
A=\sum_i c_i S_i.
\]
Check a nonzero minor of size \(n-1\) of \(JAJ\) and a basis
of translates of \(v\) by words of length at most 23.
Lemma~\ref{comp} applies. After cancelling adjacent \(x\)'s these
translates use at most twelve. With \(\deg X\le4,\ \deg J\le24\)
and \(d=0\) or 24 bounding \(\deg v\), the three determinant degrees
are bounded by
\[
 C=n(72+d),\qquad(n-1)(C+96),\qquad248(48+d).
\]
Their sum is 119424 or 138720. Adding \(6\sqrt q\) for the trace
still leaves a point for \(q\ge2^{17}\) away from seven and for
\(q\ge7^7\) at seven, provided an initial certificate exists.

\subsection{Integral certificates}
With the lists in Appendix~\ref{data}, at \(s=1,-1,2\) use the same 248 cyclic words, 39 compression words,
38 pivot rows and 37 columns and rows for the last minor. Solve for
the first 38 coefficients with last coefficient equal to the
determinant of the first 38 columns on the pivot rows. Substitute in
all 248 rows. Adjointness uses the bilinear form, without conjugating
the scalars. Fraction-free elimination on integer pairs, checking
each division by multiplication, gives the following gcd over the
three samples of the products of the three norms
\(N(a+br)=a^2+ab+b^2\):
\[
2^{5276}3^{5619}7^{237}19^3 97^{39}.
\]
Except for \(7,19,97\), one sample therefore works at either root.
It solves the prime field for \(p\equiv1\bmod3\), and the quadratic
field for \(p\equiv2\bmod3\), by the displayed trace.

For precision, 37 input basis columns may be packed at intervals
of \(640+b\) bits where \(b\) is the maximum bit length among the
coordinates of \(c\). The maximum row sums of absolute values of
both coordinates are below \(2^{16},2^6\) for \(X,Y\). Use
\[
z=x+yr,\qquad \nu(z)=\max\{|x|,|y|,|x+y|\}.
\]
Multiplication by \(r\) gives coordinates \(-y,x+y\), of sum \(x\),
so preserves \(\nu\). Thus
\[
\nu((a+dr)z)\le (|a|+|d|)\nu(z),
\]
and the maximum of \(\nu\) on a column controls both output
coordinates. With the two outer sums and either word direction
there are at most 24 occurrences of \(X\) and 36 of \(Y\), and
\(49\cdot78<2^{12}\) summands. Including the coefficient sum and
sign costs \(16\cdot24+6\cdot36+12+2<640\) extra bits. All packed
operations are linear. Unpack signed coordinates before taking
determinants.

\subsection{Finite remainder}
The small-field table in Appendix~\ref{data} comprises 51 fields.
Include the three exceptional prime fields and all powers below
\(2^{17}\) of exponent at least two congruent to one modulo three,
omitting the quadratic fields already covered. The powers of seven
stop at exponent six. In each row \(h\) gives the base-\(p\)
coefficients of the right side of \(u^f=h(u)\). Check that \(u\)
traverses the nonzero residues. Encode zero by zero, and \(u^i\)
by one plus the least residue of \(i\bmod(q-1)\). The entries
\(r,s,\tau\) use that encoding. Check the relations, recover the
trace and test against Frobenius for every proper divisor of \(f\).
The image and compression ranks are \(38,37\) or \(35,34\);
adjoining both generator images to the cumulative span of \(v\)
gives 248 by step 23. At seven choose independent columns from
the following 65 words in order, adjoining column 56 (zero based)
for the relation. Read twelve bits per hexadecimal triple from
least significant up, using \(xy,xy^2\) for zero and one.
\begin{verbatim}
9fb d94 d1d c82 6d6 061 be6 a46 801 102 9c5 074 fcb
e54 11d 537 2f3 01c 666 c25 33d 25e 257 79f 26d 790
155 039 fa7 a71 a03 a39 b87 61f d96 509 6b3 8dc 661
b92 34b 602 8e8 51f 1c4 771 bb6 b23 ad9 6a6 e4d e1d
c70 70f def 8e2 262 aef 9f8 884 7de 143 e55 923 93f
\end{verbatim}
Normalizing the added coefficient to one scales the minor relation.
Thus the three exceptional characteristics also have starting
certificates, completing this branch by Lemma~\ref{rec}.

\section{A bounded-degree curve for large fields}\label{curve}
We give a second argument in characteristic three for \(f\ge257\)
and prove the theorem when \(p\ge5,\ p\ne7,\ q\ge2^{408}\).
We first treat the latter base point geometrically.

\subsection{Descent at the monomial point}
Use the undeformed pair of \S\ref{split}. If the cube roots do not
split, Frobenius inverts the torus parameters. The map
\(e_r\mapsto e_{-r},\ h\mapsto-h\) preserves brackets by simultaneous
negation in the sign rule and interchanges the root groups. It is
inner: divide by a representative of the negative identity in the
Weyl group. The residual scalars multiply at root sums and invert
on opposite roots, hence come from a torus element. The involution
fixes all \(n_r\) by the rank-one identity reversing the two root
groups. Lang's theorem descends the pair simultaneously.
\subsection{Separating the root spaces}
Let \(D\) be the kernel on root permutations of \(H_0=\langle X,Y\rangle\).
It is toral of order divisible only by two and three. Breadth-first
extension of positive words gives 504 permutations. Subtract
exponents columnwise for lifts with equal permutation. The 112
nonzero differences have 240 distinct nonzero columns taken together,
separating all root characters without needing generators of \(D\).
Each entry below counts full cycles, then lists exponents on fixed
lines with multiplicity.
\[
\begin{array}{cc|ccc}
\text{representative}&\text{length}&X&Y&P\\\hline
0&72&36&24&10;\,0^2\\
1&84&40;\,3^4&27;\,4^3&12\\
2&84&40;\,3^4&27;\,2^3&12
\end{array}
\]
On the Cartan space the three differences from the identity have
ranks \(4,6,6\) by minors of gcd \(1,9,1\) and the upper bounds
from reflection lengths and rational order seven. Stack the first
two for rank eight (minors of gcd three). Total fixed dimensions
are \(120,80,38\), with no common fixed vectors or covectors.
\subsection{A tangent detected by relations}
Vary \(Y\) by \(g^{-1}Yg\). The linear constraint is the kernel of
\[
A(v)=(1-Y^{-1})v\bmod (1-P)L.
\]
It has rank 38 since the cokernel is dual to the common fixed
covectors of \(P,Y\). On either 84-space \(V\) the rank is 12
and the space of trivial directions has dimension \(40+27\).
\[
\dim\big((\ker A\cap V)/(V^X+V^Y)\big)=84-12-67=5.
\]
Choose a functional \(l\) killing the trivial directions and detecting
one of these quotients on the kernel. This is possible rationally:
the sum of the two 84-spaces is stable, since the twist permutes
them and preserves the unique 72-space. On the kernel the condition
that both projections be trivial cuts out a proper rational subspace.

For \(v\in\ker A\) with \(l(v)\ne0\), the right logarithmic
derivatives of words equal to one at the base point span an
\(H_0\)-stable space by the cocycle identity. If they vanished in
a nontrivial tangent projection, that component of the free-group
cocycle would descend to \(H_0\). Average over \(D\) to make it zero
on \(D\). Normality forces its values to be \(D\)-fixed and hence
zero. An inner cocycle with \(X\) unchanged requires the conjugating
direction in \(V^X\) and \(v\) differing from it by an element of
\(V^Y\), a contradiction. The distinct \(D\)-characters now extract
one root vector and the group supplies the entire orbit. Adjoining
all pairwise sums which are roots twice increases either 84-set to
168 and then 240 roots. Bracket constants are units and opposite
brackets supply the Cartan space.
\subsection{A ternary alternative}
Use the \(\mathrm{Th}\) subgroup of \(E_8(3)\) in \cite{atlas}.
Its minimum faithful degree is 248 \cite[Table 1, p.~132]{jansen},
so it is absolutely irreducible (all trivial factors would give
a 3-group). Take a Hurwitz pair by \cite[Lemma 2.1]{ash}.
The fixed-space conditions in \cite[\S5]{pierro} over the ternary
field give
\[
d_X=120,\quad d_P=38,\quad d_Y\in\{84,88\}.
\]
Here \(H^1(\mathrm{Th},L)=0\). Indeed an elementary abelian group
\(A\) of order 32 has
\[
\dim L^A=\frac{248-31\cdot8}{32}=0
\]
by averaging the integer lifts of the signs, since the involutions
form a single class. Choose \(A\) with normalizer \(2^5.\mathrm L_5(2)\)
and take the centralizer \(2_+^{1+8}.\mathrm A_9\) of an involution in
\(A\) \cite[\S2, Theorem 2.2]{wilson}. Each has a normal 2-group
with zero fixed space, since the extraspecial group contains an
elementary abelian subgroup of order 32. Averaging makes each
restriction inner. The two conjugating directions coincide since
their difference is fixed by \(A\). The centralizer is maximal
and misses the factor 31 of the normalizer, so these subgroups generate.

Again use
\[
A_0(v)=(1-Y^{-1})v\bmod(1-P)L=0,
\]
of rank 38. The trivial directions have dimension 204 or 208,
leaving six or two dimensions. Choose \(l\) as before. Cohomology
vanishing implies some relation has nonzero derivative. With
\(m=248^2\), some positive word of length at most \(2m-1\) has
trace with nonzero derivative. Indeed choose \(m\) basis words of
length at most \(m-1\) including the identity by Burnside's theorem
and successive spans. Subtract from each right generator multiple
its expansion at the base point. The derivative of this difference
would be trace-orthogonal to the basis if all the short trace
derivatives vanished. Hence the derivative would vanish, the same
multiplication table would hold over dual numbers, and all relations
would have zero derivative. Inverses can be written positively.
\subsection{A quartic slice}
For \(q>78\), any 39 independent rational functionals on \(L\)
are independent on the tangents of 39 simultaneously conjugated
root groups whose ordered product and inverse have degree at most
four. To see this, use the invariant pairing to represent the
functionals by a subspace. Its orbit closure in the Grassmannian
has a Borel-fixed point. By weights this limit cannot contain a
nonzero Cartan vector, since a simple root detects it and the
positive root groups would then give the upward closure of a
simple root, at least 57 lines. A negative root would give a
coroot. Thus the limit consists of 39 positive lines closed upwards
under simple-root addition. Their opposites pair perfectly, an open
condition also achieved by a translate of the original subspace.

Parametrize a dense part of the group by 248 root factors, including
eight conjugates by opposite simple-root elements so the differential
at zero is onto. The pairing determinant has degree at most 78 in
each variable. Interpolation yields a rational translate. Apply the
inverse translate to the opposite lines.
For the degree bound, list positive roots with upward closure of
size at most 39 (there are 51). Start at each weight, including
zero, with empty union. Add any listed root provided the result
is a weight and adjoining its upward closure leaves union size
at most 39. Retain distinct pairs of current weight and union.
The counts after successive steps are \(2958,5968,3643,339,0\).
Negating weights treats negative factors. A quadratic term uses
two steps via zero. This proves the degree bound in either order.

\subsection{Local equations and normalization}
Apply the slice to the 38 equations and \(l\), writing \(g\) for
the product and \(P(t)=Xg^{-1}Yg\). Use
\[
P(t)^4g^{-1}-P(t)^{-3}g^{-1}=0
\]
of degree at most 28 after cancellation. The differential of the
seventh power, translated to the identity, induces the seven-term
isomorphism from coinvariants to invariants. Choose 38 independent
entries. They cut out a smooth local curve. The inverse image of
the original product class has local dimension at least one by
the intersection inequality, since the centralizer has dimension
at most its Lie fixed dimension 38. Thus this unique geometric branch
satisfies all equations, is defined over the field by uniqueness,
and has tangent detected by \(l\).

At the ternary point irreducibility is open. In the other case a
generic proper submodule defined after finite extension would
specialize at the origin to a proper subspace by taking a saturated
summand over a valuation ring. Divide each relation minus identity
by the original local parameter. The divided matrix still preserves
the summand by saturation, even with ramification. The limit is
stable under the derivatives and hence is a Lie ideal by the two
rounds of brackets. For \(p\ge5\) the Cartan weights distinguish
all roots and zero (coordinates on simple coroots between \(-2\)
and 2). A nonzero Cartan vector produces a root vector by bracketing,
and opposite brackets and nonorthogonal roots propagate to all
roots, a contradiction.

For a projective curve of degree \(\delta\) in \(\mathbb P^{m+1}\)
with \(m\) generically independent differentials of defining equations
of degrees \(d_i\), its normalization satisfies
\[
2g_C-2\le\left(\sum_i(d_i-1)-2\right)\delta.
\]
Project by general linear coordinates \(U,V\) with no common zero,
separably of degree \(\delta\). The determinant \(J\) of the
derivatives in the remaining coordinates has degree \(\sum(d_i-1)\)
and is nonzero generically. On \(U\ne0\), let \(B\) be the normalized
ring finite over \(k[t]\), \(t=V/U\). In \(B\otimes_{k[t]}B\)
take successive divided differences of the equations to get
\(M(z-z')=0\) in the other affine coordinates. Write
\(\det M=\sum a_i\otimes b_i\). It restricts to \(J\) on the diagonal
and vanishes between distinct generic embeddings since \(t,z\)
generate the field. For any trace-dual element \(h\),
\[
Jh=\sum_i a_i\operatorname{Tr}(b_i h)\in B.
\]
Thus \(J\) belongs to the different. The other chart gives the
same bound, even over singularities and in wild ramification.
Apply Riemann--Hurwitz \cite[\S\S49.8,49.9,49.12,53.12]{stacks}.
Here \(\delta\le D=28^{38}\) by B\'ezout and \(2g_C\le2+SD\)
with \(S=38\cdot27\).
\subsection{Removing exceptional points}
Choose a generic word basis as above, \(m=248^2\), and form its
trace Gram determinant. It is nonzero generically. In characteristic
at least five it vanishes at the monomial point preserving the
Cartan space, so some entry is a nonconstant word trace. In
characteristic three use the short word found earlier. The resulting
word \(W\) and trace have degree at most \(B\) where
\[
B=8(2m-1),\qquad \deg\det(\mathrm{Gram})\le Bm.
\]
Take \(N=M\) from Lemma~\ref{rec}, replacing it by
\(\operatorname{lcm}(M,|\mathrm{Th}|)\) at three. Some entry of
\(W^N-I\) is nonzero generically or all eigenvalues would be constant.
Discard its zeros, the Gram zeros, points at infinity and parameters
with subfield trace. A degree-\(d\) expression costs at most \(d\delta\)
zeros on the normalization. The Weil bound leaves at least
\[
q+1-\big(2+(S+2B)D\big)\sqrt q-(1+Bm+BN)D.
\]
At \(3^{257}\) and \(2^{408}\) these bounds exceed \(0.053q\)
and \(0.248q\), respectively, by squaring the positive sides.
Relative losses decrease thereafter. All tests therefore hold at
one point, as required.

\section{Half-spin deformations with quadratic correction}\label{spin}
Here \(f\) is odd. We handle \(p=5,11,17,23,29\), also
\(47,59,71,83\), and finally \(p\ge107,\ p\equiv11\bmod12\)
with \(p\bmod7=1,2,4\). Above the curve bound one may already
use \S\ref{curve}. Starting in a subgroup of type \(D_8\), we
deform across its two invariant summands and correct the bracket
error at the seventh power.
\subsection{Exterior coordinates and group membership}\label{cliff}
Let \(W\) have hyperbolic basis \(e_0,\ldots,e_7,f_0,\ldots,f_7\)
with pairing \(H(e_i,f_j)=\delta_{ij}\). Represent \(a\wedge b\)
by \(z\mapsto H(b,z)a-H(a,z)b\), pairs ordered lexicographically.
Clifford operators \(c(e_i),c(f_i)\) act by exterior multiplication
on the left and contraction on the exterior algebra of the first
half, ordered by bit masks. On the parity-\(k\) part \(S\) set
\[
\rho(a\wedge b)=c(a)c(b)-H(a,b)/2,\qquad \beta(I,J)=[J=I^c]\,(-1)^{\sum_{i\in I} i}.
\]
On \(L=\bigwedge^2W\oplus S\) use the orthogonal sum \(G\) of half
the natural trace pairing and \(\beta\). Use matrix commutators,
the action \(\rho\), and \(G([u,v],D)=\beta(\rho(D)u,v)\).
The Clifford relations make \(\rho\) skew-adjoint.

Relative to \(H_i=e_i\wedge f_i\) the nonzero exterior weights
are sums of two signed units and spin weights are half-signs
positive on the mask. Use simple roots
\[
\tfrac12(1,-1,-1,-1,-1,-1,-1,1),\quad e_0+e_1,\quad e_1-e_0,\ldots,e_6-e_5,
\]
reversing the last coordinate for odd parity. Their Gram matrix
is the Cartan matrix. Opposite brackets are the pairing times
the coroot. With zero-based indices put
\[
\mathcal E=\{(0,2),(2,3),(1,3),(3,4),(4,5),(5,6),(6,7)\},\qquad \epsilon(a,b)=(-1)^{\sum_i a_i b_i-\sum_{(i,j)\in\mathcal E}a_j b_i}.
\]
Write \(z_a\) for the weight basis and \(c_{ab}\) for its bracket
coefficient at a root sum. Compute by Leibniz on exterior squares,
by \(\rho\) on spinors, and by pairing with the dual exterior vector
for two spinors. The dual changes each index by xor with eight,
negates, and takes the sign of reordering. Exterior and contraction
signs are the parity of the lower occupied bits. Give simple roots
sign one. For increasing heights use the first simple root \(a\)
with \(d=a+b\), \(b\) positive, and set
\[
n_d=\epsilon(a,b)c_{ab}n_a n_b,\qquad n_{-d}=-G(z_d,z_{-d})n_d.
\]
Apply the second formula to simple roots too. Of \(240^2\) ordered
pairs 13440 have root sum in either parity. Direct substitution gives
\(|n_a|=1,\ n_an_bc_{ab}=\epsilon(a,b)n_{a+b}\) throughout.
Thus \(n_a z_a\) have the required signs including the negative
coroot at opposite roots, over \(\mathbb Z[1/2]\).

Given \(T\), verify a parity-preserving lift \(F\) on the full
exterior algebra by
\[
T^{\mathsf T}HT=H,\quad \det T=1,\quad Fc(a)=c(Ta)F\quad(a=e_i,f_i),\qquad (F|_S)^{\mathsf T}\beta(F|_S)=\beta.
\]
Then \(\bigwedge^2T\oplus F|_S\) belongs to \(E_8\).
Over the closure the orthogonal root generators
\(1+t(a\wedge b)\) for nonpaired basis vectors lift to
\(1+t c(a)c(b)\), exactly the corresponding root action on \(L\).
Any two intertwiners differ by a scalar since contraction and exterior
multiplication generate every matrix unit via projection to the
vacuum. The form forces sign \(\pm1\), and minus on \(S\) alone
comes from the lattice character trivial on the index-two \(D_8\)
lattice. Rational coordinates now suffice. The vacuum image spans
the common kernel of all \(c(Tf_i)\), a line by transport. Normalize
its first nonzero entry as specified, then use columns
\(c(Te_{i_1})\cdots c(Te_{i_h})F(1)\) for increasing mask indices.

\subsection{Nine lines}
With \(X,Y\) lifted from \(T_X,T_Y\), use
\[
N=\operatorname{ad}u,\quad D=\operatorname{ad}(t e_0\wedge e_1),\qquad X_s=\sum_{i+2j\le4}\frac{s^{i+2j}N^iD^j}{i!j!}X,\qquad P_s=X_sY.
\]
Only masks containing 0 and 1 occur in \(u\). For the grading by
\(H_0+H_1\) they have degree one, degree two is spanned by
\(e_0\wedge e_1\), and the range is \([-2,2]\). Thus \(N,D\)
commute. Multiply the individual grade-one root elements and
supply the degree-two root coefficient minus half the ordered
bracket sum. The two-step product identity gives the displayed
truncated exponential over the rationals and hence by reduction,
with no division by five. More generally one may use \(v\wedge w\)
for a totally singular plane annihilating \(u\) under Clifford
multiplication. Complete to a hyperbolic basis, adjusting determinant
on the complement, and use the spin lift.

The following entries specify the parity, correction and trace
\(\operatorname{tr}(P_s^2Y)=As^2+Bs^4\). Fixed dimensions at one
are \(120,80,38\).
\begin{center}\small\begin{tabular}{ccccc}\toprule
\(p\) & \(k\) & \(t\) & \(A\) & \(B\)\\\midrule
5 & 1 & 4 & 0 & 4\\
11 & 1 & 9 & 6 & 6\\
17 & 0 & 4 & 15 & 1\\
23 & 0 & 1 & 8 & 22\\
29 & 0 & 21 & 20 & 23\\
47 & 0 & 37 & 1 & 15\\
59 & 1 & 57 & 41 & 56\\
71 & 0 & 45 & 64 & 69\\
83 & 0 & 19 & 0 & 79\\
\bottomrule\end{tabular}\end{center}
Read the accompanying hex records as exactly 546 base-\(p\) digits
from the least significant end. Take two row-major matrices of size
16, the first nonzero vacuum coefficients for their lifts, then the
32 entries of \(u\) in increasing allowed mask order.
\begin{verbatim}
p = 5
81cb842bd1152494bd9cace3ff1ea21d2233f51aeff62ea9998e30ca94c7afdc74222c2a43f7
589c644935aeae2a4f9a999ae740434beb1e7a8e45784b62870bd1f0c622d599f172825264cf
0732f080c2b84835146c8f83d07571160099140949cefd6b804e4ef044f1940556967c208637
3e486db967caead8276309ba8734cb99db186c73cf65aa274c5cbc503bfb7ce1fbdcf7670090
c959919909b5f
p = 11
8c4c04e0e14f5118b2d28d97c747f330db1f671fe82ec652280e2cc8fb3351229116bc2d3865
0189c928c8e6cc4f7b59b359b216c1ae5e6bcdc2a7101b4efcd02c493d930aac414072bee11f
98a881924389ab51ba870f30f2829bfb5a3b82e6c272357e3c5b1bf446865e11e72abd608618
43ff517210cf627303458a134e5e71a44d99a05255239ea24713a50d26245e60948845ad0535
bc994a6b4bfd475f211b5fe4d1c5ddb4959ef5d3318e14c3e89422e6b6f655d1742d6aab7fbc
49164c203092b4ccd5f484d353bea5cc2b0665c9b2364867ef354a8d651a86bf026bd870f355
2cd9d724da9c98c7
p = 17
a0a75e15916572394f55df221ceb91fff923d530aa9579a7ac500d095be04c19bc83149aea71
10a6765366ea688ddf00de0627657cb2dcb7fc130cc9abd653fea56d8093bc3f2d931a68a38a
c521399dd4247dd42e7950b7daea1cadb8be1be0aecd7fe84609f7fdd72c635e32d17d6f4e57
a4fdc9e13311ea975fb3fdc4a17302d3141fbe28e8bc0956b9b646702d1744d5594dabd583c4
b354f5533b2fb0f224ef7e5d2b58e6f49d078de6344308f7bdc1a76684f294f1da776360297f
667aa7944d86962e82015153470c8e54953399e7cb9a094058468b2fbf82aba8f7ba7c677685
2089930ff1e9e972fd46258b2b82affd4e96b2c434d3cdb25fa936e171f0ba80fbe037b78610
c2d42a164abe4fcff46199fa3d
p = 23
365f8f2a7e43e0ed61f6a70dd115b41f5810090d54aeec6666a16e86842de3ed33c777382e4b
23effdace7d0298f5f56557a7ef42faaa51dacbae01ce111b003cd9fbe121475c27c3f88209f
acf966b5f13662f101c774d5bb3e9e3b2114f838ee53f0d9b514f52b651a0f521370ee9c5e9e
0f98e16377f80b3590919728302b05feb2e2845c69e778697c7ed5e1979bf13532d250a74977
23543fa0f08e38822709575346364d6bd99b831db392537093e0df8a17d00327b83ce65d1bce
11780555a0696bc1b6fcd283a1bfba7e39fd188823b81c9b5a3007ddc1ba1c10bd264269aca7
76bf649670558de554f4b287b0b8bdfba7fbbade3954ba8e13eb27556507f8dd1e951605b1d5
048550eb350879663cc021388c65572cfa69297cf5c7585cdfac5f11134b501a67bce887b152
809d67806d
p = 29
12afde20a8544bc2df65246e675b81b66be64c007c612ff8bd2e7fdedef2b07f727223612ba4
d6ccf33e80df90c49decf0445b6c54f1f62859c5dedbbeab26fa5aa6d1075d8051eb39f1d07d
57e4deae4a0ab6bd9de832678b5624f3314eb390f23c2fd034892847f229e308fd3bd02bfe5c
89913a4a24cd33fe3d0225a9d9ccf1b6b4d956573ecf182aef2d95f22eaa42e608449d3a19a7
acb3d07356c6f233191a51fa1ac38d634141c853e9965dd25999c478e560a24356fc1cdcd52c
8f90f01498f955ee5bfb068d796b4668bd175f6d0e42c24fed9de388cbe2dea35de8534379c4
7768091e9fec224dbb4389ef2f6ebf6bd2ecb0ce8fcd6dcc11ac9f5c6f861d7cdf0112227e08
4fe5bb55da6efd6cd5ae6850185e3d83085e7ea9dedd8af9612699d155c0dccdcb5eef9eee5c
0ae50966c2735c29bcfba93435538caf705e3073b795abccdc4a87bb
p = 47
1300c97660141db77f2633d86bd905fed11671016dc524ea680b2895edc86c368faec4b06e7c
331514b9bf99c998b4162697e68a5df56fd160e8dde82c6caf1b03ac0a3477cca8ead0afd8d2
5a0cd4aa49a1ef1da54ac719b760132497c38b39fd0673a6a825e72d6855f539841981a075bf
d4ef8a18eaf4f72b39fb9b7fba45f7deebb1d8d6c1ec2b2bcbd1d9caf12a442b3741373b8019
057ef03c80ad28cd18c26f8d4bcd2660ae2b4b9828ad6e4dec718b4b9d5bb18cb291d6ab7fb2
dfe26bfe8193f9567c43af530e06e375b02e3cc48702f2b2c0d96b9f6adae03bb90e40beb847
22296447157121b4a64d624506fcde26b2a1c504ab238b73b6234cc48edd33441b99dbf4b7ca
42cd5c671a81fb4ab2d876a9a9faa550bd1def2a113f59b74959f5e5c1424eb217d04e9ebcc3
b898ab0219a938bf5efa3c9bf857bb1882c21c0769ea842f2db242211e4c0784297538bc86b9
dc8fe319e81c7a352d4409129e904a5e1bc516b896f1c77a9bdf50326c8806757e0a00eaf64
p = 59
caa94acf714b2ae5b2d010d712687fcd02d9c8c33beed1e02d1179d25f56c35e9189f79cb084
9a2379fc616e75ca4c9d7b6caf27468b6f250514110721cbb68821697517fb9d1ba2de993160
bb4b8875239b0c137aa93fde747863a95781042e04d13fa624105340d60d7fa7814bb976487b
b5cba99c9040e011fe4d4080e23a5ff2c9ef177b01556dca066aefbb38d60d75a8cd0d6985c3
58bc9e84fcb1baef962f5f977fb49c9cc2c8558fb28c61acc14af57bbd9cc710a5a31be5732e
8e18441c5b09d29ab66324fa8c6c0f0627b6a43f1ee531f4d671b7da743c72ed0a648ebd50be
1afff5bc7fb91e0e3075612353da07f57f6e36bac8742b0bb83d4cb5c2557dbe98a4ae6433da
3e0d4c9811d698455d53d98fcbf23e970c754a4c6e7d14f6e3f91dd2d8a93bd1bb6418516c36
21bccca5f2bef207da01deeb09b0d3ffaec6fcaf9c0142a90e28ced160e27cc93b38ea59c25e
455cdbd290d89d5bacca69b0f31452946c7a121ef1dcbff812b818b7174a6d9bc6c749a6f4e1
6b1597c6e9b14e45872bd619ce612122cbffa040ef1
p = 71
12a4c30d91868d576ebb60f437a27fdf47fd39340438e66a263687eb5a4501b56ead10561b54
b8fb04aeba76a12336a30dc86eaa6b632d307546eee9499f007d4afd3bc9593f7cf795f5fe5e
cc0a2429d19c4be20aa93dbf53fa34ccc0cad0139f887cbafd4e0cb8013a3cec802de8986ad1
3085edf1c90fe3f91ff3e254f33cc99221a60dfabd7d935d78a0438991075270900e658384ea
15436e6cd74a22e5eda202b457c42eb8043b5ae8b7a6d4ce7bf2b51e424a5615583379049a69
e42ee61cecd381cb7fb8f7cf834bc96628d1bde4106230f58feae2e7f13b06b9001845a11b7c
0eae6e25ad8d0b4ecac854f2b5f3c9e6eba05d34030db17fdd1b65c9d4fe43dfab945e2236de
7bc71c6469a180c6b027943fa7b1eb5623b7eedb2db26303ad65591d488a116b233e578d4f7d
7a603dc259188d155ed9389f8b308c85fb63d397ec33575923690d87863105f103e4298cfed7
ab0349a9576a2251419818c716fc4687d012cab85c06d7fc198f7867c62f1d10b6679e9542eb
aad2cdc7de630105e18280151eb62f758ada5f84aa335fc11a95e3eba3f49301f09ef1cd055c
336d
p = 83
9dbbb52426f1bee03c926435c528d1d29c655f2ae05a4fcdf892bf7688a70e954294ba78f09d
89ddd55bc7bb3f5012e3d66092f9595e2bbbdd69768b64b009f2a286bae15b7255fa4c2f39f6
da6b4ee13f43772e9ffd8ddada31242ad47ec36dd5d333f8291f3a16e713ae320d7b9fd389d5
bc5986131b2547ce3e7514fc74fb4f97b6124f23420171c8b7148be6d09cfee78ad5fed538c1
74f88745c5b168bed496bb433c9396bd618148000139b07d7dac16cb37ce090dc7fb10012ba3
9d82931c6cad612625e4476c631f97a324f0228d61dd3dd2dc8400778159fba9b392762e2902
fe0de10843eada457eb6e87d54ffd4840d27a0a5d1cffd7cd85be27db7a4a407b1b7ee6a2f37
2b83881719e714f3b6f3b18246d7246d6eb963fd1f35af2bbf587636478cee651d1ae30d5d52
2bc406964dd6c2103f828e7971873d1df14096990c02a4224674b60a922061df277fc724573e
daf68aa67065e2bb9ae136dc6016fb68ded31a8a80b830a77672eb62258bdd6fd2a70c895fe1
e361d24d413052ba4c3cc3b77a90f23ab5d1a1a63ce084e93ac924affd016bc4e6092694d7a6
a9e42fc44a2f1d39fb6289d0ee2dfd2299
\end{verbatim}

Set \(L_0=X\), negative terms zero. Compute
\[
i L_i=N L_{i-1}+2D L_{i-2}\quad (1\le i\le4)
\]
Compare \(\sum_{i+j=h}L_iL_j\) with \([h=0]I\) through eight,
and starting at the identity replace \(R_h\) by
\(\sum_{i=0}^4 L_iY R_{h-i}\) seven times retaining all coefficients.
Each row gives the identity in both tests, with \(Y^3=1\ne Y\).
Two iterations followed by right multiplication by \(Y\) give the
listed traces. Thus \(J=\sum_{i=0}^6P_s^i\) has rank 38 throughout
by constancy of projector rank.
\subsection{Compressed tests}
Start with column zero \(b\) of \(J\). Use the 65 words of
\S\ref{split}, at \(x=X_s,y=Y\). Take the first 38 independent
columns among \(JS_ib\), \(S_i=w_i+w_i^{-1}\), add column 63
and normalize its coefficient to one in the relation. Let \(V\)
contain the first independent columns of \(J\).
Verify that \(J(\sum c_iS_i)V\) has first column zero and rank
37. Test cyclicity by iterating \(H\mapsto H+X_sH+YH\) from
\(\langle b\rangle\).

Here \(w^f=h(w)\). Take \(s=1\) in prime fields except that \(s=2\) for
\(p=5\), and \(s=w\) in extensions. The last column is
\(1+\log_w(\operatorname{tr}(P_s^2Y))\), after checking that the
powers of \(w\) traverse the nonzero residues.
\begin{center}\small\begin{tabular}{cccc}\toprule
Prime & Exponents & Right sides & Trace codes\\\midrule
5 & 1,3,5,7 & \(2,\,2+w,\,2+w,\,2+w\) & 3,67,1567,39067\\
11 & 1,3,5 & \(2,\,7+w,\,2+w^2\) & 1,592,27859\\
17 & 1,3 & \(3,\,3+w\) & 9,1902\\
23 & 1,3 & \(5,\,10+w\) & 20,4655\\
29 & 1,3 & \(2,\,3+w\) & 14,14625\\
47 & 1,3 & \(5,\,5+w\) & 27,66384\\
59 & 1,3 & \(2,\,8+w\) & 40,96614\\
71 & 1 & \(7\) & 18\\
83 & 1 & \(2\) & 44\\
\bottomrule\end{tabular}\end{center}
All nineteen tests give the stated ranks and dimension 248 at
step 23. For each trace code \(d\) and proper divisor \(j\mid f\),
\((d-1)(p^j-1)\not\equiv0\bmod(p^f-1)\). For comparison \(s=1\)
fails compression at five and gives prime-field trace in extensions.

Freeze successful prime-field choices, using signed minors for
the relation. The degrees of \(J,b\) are at most 24, those of
words and inverses at most 48, so each first column costs 96.
The three determinants cost at most
\[
38\cdot96+37(38\cdot96+96)+248(48+24)=160032,
\]
since a word of length 23 uses at most twelve uncancelled \(X_s\)'s.
The trace loses less than \(8\sqrt q\) further parameters. Together
these costs are below \(q\) at \(q\ge2^{18}\), proving the nine cases.
\subsection{A uniform family when minus seven is square}\label{sqrtseven}
Work over \(\mathbb Z[1/210,r]\), \(r^2=-7\), in blocks \(8+7+1\).
On the projective line over seven (infinity last) let \(T_P,T_X\)
act by translation by one and negative inversion. On the second
block use \(T_P=R\), the forward seven-cycle, and
\[
T_X=\begin{pmatrix}0&1&-1&0&1&0&-1\\1&0&-1&0&1&0&-1\\0&0&0&-1&0&1&-1\\0&0&0&0&-1&1&0\\0&0&0&0&-1&0&0\\0&0&0&1&-1&0&0\\0&0&-1&1&0&-1&0\end{pmatrix},\qquad B=\operatorname{circ}(3,-1,-1,1,1,-1,-1).
\]
The last line is trivial. Each block satisfies
\(T_X^2=T_P^7=(T_XT_P)^3=I\); the invariant form is
\[
H'=\frac1{224}\operatorname{diag}(20I+15\mathbf1\mathbf1^{\mathsf T},-128B,-224).
\]
The augmentation constituent on eight letters and the second
seven-space are inequivalent, the latter having a one-dimensional
fixed space for the element of order three. Form two frames
\(E_\pm\) with first two columns respectively (bracketed exponents
denote repetitions)
\[
v=(1^{[7]},-7,1^{[7]},1)^{\mathsf T},\quad (2^{[8]},1^{[7]},-4)^{\mathsf T},
\]
\[
(1^{[7]},-7,-1^{[7]},-1)^{\mathsf T},\quad (2^{[8]},-1^{[7]},4)^{\mathsf T}.
\]
Append three columns on each seven-cycle augmentation, taking the
first three of \((D\pm rI)(I-R)\) where
\(D=\sum_{j=1,2,4}(R^j-R^{-j})\). There \(D^2=-7I\).
Each frame is totally singular and the cross-pairing invertible.
Use \(E_+\) and \(E_-(E_+^{\mathsf T}H'E_-)^{-1}\) so \(v=e_0\).
Lift \(X,P\) with even parity and vacuum coefficients
\(-2688000/43904000,1\) at zero, and put \(Y=XP\).
Here are the triples \((m,a,b)\) giving all nonzero entries
\(u_m=(a+rb)/13440\).
\begin{verbatim}
(5,-201600,201600) (9,-201600,201600) (15,100800,20160) (17,-403200,0)
(23,-60480,20160) (27,20160,-20160) (33,84000,-60000) (39,8400,-10800)
(43,25200,-3600) (45,67200,0) (51,21000,10200) (53,67200,0)
(57,16800,-16800) (63,-33600,-6720) (65,168000,-60000) (71,0,-10800)
(75,29400,600) (77,84000,16800) (83,8400,6000) (85,33600,0)
(89,67200,-33600) (95,-33600,-13440) (99,1575,-675) (101,6300,-300)
(105,4200,600) (111,3360,840) (113,4200,1800) (119,2940,-420)
(123,3360,-1680) (125,-10080,-3360) (129,126000,-6000) (135,12600,-7800)
(139,12600,3000) (141,16800,16800) (147,8400,4800) (149,33600,0)
(153,67200,0) (159,-3360,-10080) (163,1575,675) (165,-4200,2400)
(169,-6300,1500) (175,-2730,1470) (177,-6300,300) (183,210,1050)
(187,4410,1470) (189,10080,-3360) (195,0,900) (197,-10500,-300)
(201,-10500,-1500) (207,-5250,630) (209,-4200,-2400) (215,-1890,630)
(219,1050,2310) (221,13440,0)
\end{verbatim}

The matrices \(T_X,T_P,F_X,F_P\)
have respective denominators \(2240,2,43904000,2\). Check the intertwining
and forms and \(X^2=P^7=Y^3=1\). Put \(w=T_Xv\). The two vectors
are singular and perpendicular, with \(w_1=-1/7\). We have
\(c(v)u=0,\ F_Xu=-u\), so \(c(w)u=0\). Put
\[
N=\operatorname{ad}(u),\qquad D_2=\operatorname{ad}(-245r\,v\wedge w/512),\qquad X_s=\exp(sN+s^2D_2)X,\qquad P_s=X_sY.
\]
The coefficient recurrence of the nine lines, using \(D_2\),
gives commuting operators and vanishing terms at degrees five
and six. By multiplication
\[
X_s^2=Y^3=1,\qquad P_s^4=(Y^2X_s)^3,\qquad \operatorname{tr}(P_s^2Y)=1+\frac{225}4s^2+\frac{354375}{1024}s^4.
\]
At zero the trace of \(J\) is \(7\cdot38\). Its rank is constant
38 in characteristic zero. All minors of size 39 vanish identically,
so reduction gives an upper bound. We prove the matching lower
bound at the chosen points.
\subsection{Short cyclicity certificates}\label{short}
Let \(V\) contain 38 columns of \(J\), starting with \(b\). Use 39 words
\[
w=X_sP_s^{a_1} X_s\cdots P_s^{a_h}X_s,\qquad 0\le h\le4,\quad a_i\in\{\pm2,\pm3\},
\]
with empty sequence giving \(X_s\). Form symmetric
\(F_i=V^{\mathsf T}G(w_i+w_i^{-1})V\). Require the first columns
of the first 38 matrices to form an invertible matrix. Use the
unique projective relation on all 39 first columns, requiring
the corresponding combination to be nonsingular after deletion of
row and column one. Finally require 248 independent columns from
\(V,P_s^jX_sV\) for \(0\le j\le6\).
The first test makes \(V\) a basis of the nondegenerate image of
\(J\); pairing the compressed vectors with \(V\) gives seven times
those first columns. Thus the orbit span of \(b\) contains \(V\)
and by the third test all of \(L\). The second test gives exactly
the kernel line of Lemma~\ref{comp}.
\subsection{Simultaneous reduction}\label{fixedminor}
For \((s,\ell)=(1,107),(2,179)\) take the smaller root modulo
\(\ell\). Select the first independent columns of \(J\), then of
\([V,X_sV,P_sX_sV,\ldots,P_s^6X_sV]\). Enumerate sequences by
length, then product order on \(2,-2,3,-3\), skipping those
lexicographically smaller in usual integer order than the negative
reversal. Retain independent first columns, then the first successful
extra word. Both lists end at \((3,-2,3,-3)\).

Return to the number field and clear the least common denominator
of both components, using least common multiples on concatenation.
Compute the norm of a determinant of \(A+rB\) by the determinant
of \(\left(\begin{smallmatrix}A&-7B\\B&A\end{smallmatrix}\right)\).
Clear all 39 first columns together before taking the first 38.
Solve with last coefficient one and clear denominators, which
divide the first norm. Keep the common denominator of the combination
before deletion. Reduce the seven translated blocks separately,
concatenate with \(V\), select columns and reduce again.
Here are the bit lengths and the gcd of the two products:
\begin{center}\small\begin{tabular}{cccc}\toprule
Sample & First columns & Cofactor & Cyclicity\\\midrule
1 & 7280 & 192286 & 21678\\
2 & 6188 & 190914 & 18578\\
\bottomrule\end{tabular}\end{center}
\[
2^{13653}3^{486}5^{1968}7^{1368}11^{27}\cdot43\cdot137^9.
\]
No target prime divides this number, and
\((\frac{-7}p)=(\frac p7)=1\). One sample works for either root.
For extensions retain its words and indices. Each \(F_i\) has
degree at most \(2\cdot24+4(5+12)=116\), using degree four also for
the inverse product. Signed minors give total cost
\[
38\cdot116+37\cdot39\cdot116+248\cdot52=184692.
\]
The quadratic trace coefficient survives. Together with \(8\sqrt q\)
this leaves a common parameter from \(107^3\) onwards. Apply
Lemma~\ref{rec}.

\section{The exterior cube in dimension nine}\label{nine}
Both constructions in this section use an odd exponent \(f\).
\subsection{An involution fixing the fourth root}
\subsubsection{The model}
Index a basis of \(V\) from zero to eight and set
\[
L=\mathfrak{sl}(V)\oplus\bigwedge^3V\oplus\bigwedge^3V^*.
\]
Use commutators and the derived natural action. Bracket trivectors
by exterior product identified via volume with dual trivectors,
and dual trivectors by negative exterior product. For \(u,\phi\)
of opposite kinds the bracket \(D\) satisfies
\(\operatorname{tr}(DA)=\phi(Au)\). For three common indices use
the corresponding projection minus one third of the identity, for
two the single replacement unit signed by the two deletion positions,
otherwise zero.

Order the 72 off-diagonal units by rows, then \(E_{jj}-E_{88}\),
then the 84 increasing triples in lexicographic order and their
duals. Use three times each bracket matrix for integral calculation.
The roots are coordinate differences, sums of three coordinates
minus a third of the total sum, and their negatives. Use simple roots
\[
e_7-e_0,\qquad\tfrac13\sum e_j-e_7-e_0-e_1,\qquad e_0-e_1,\ldots,e_5-e_6.
\]
Taking initial signs positive, propagate as in \S\ref{cliff}, with
opposite signs on opposite roots. The simple coroot matrix with
last coordinate dropped and entries tripled has absolute determinant
\(3^7\). Enumerating \(240^2\) brackets gives 13440 root sums with
the prescribed signs, and the negative coroot at each opposite pair.
Thus the model is split for \(p\ge5\). Elementary matrices act by
root elements, placing the natural \(\mathrm{SL}_9\) inside the model
through its image.
\subsubsection{The pair}
Let \(p\equiv5\bmod12,\ p\ge41\), \(i^2=-1\) in the prime field
and \(r^2+r+1=0\) in its quadratic extension. The bar fixes \(i\)
and interchanges the cube roots. Put \(h=ir^2\); then
\(h^2=-r,\ h\bar h=-1\). Let \(P\) cycle \(0,\ldots,6\)
forward and fix the rest. Let \(X\) swap 0 with 7 and 4 with 8,
fix 2, and send 1 to \(r\) times 6 and 5 to \(r\) times 3, with
inverse coefficients on the returns. Both have determinant one.
For \(Y=XP\), \(Y^3=rI\), trivial on \(L\). Use the same letters
for the induced operators.
\[
v=e_7+h e_8,\quad w=e_0+h e_4,\quad a=e_1+r e_6+h(e_3+r^2 e_5)-\frac{(2r+1)h}{1-h}e_2,
\]
\[
u=v\wedge w\wedge a,\qquad N=3\operatorname{ad}(u-\bar u^*),\qquad X_s=(1+sN+s^2N^2/2)X.
\]
The star identifies coordinate bases with duals, and
\((1-h)^{-1}=h^2+h^3\). The contraction matrix has rank at most
one by disjoint supports and zero conjugate contractions of \(v,w\).
The two summands commute by the two-index rule. Each is a conjugate
root direction by decomposability, and \(N^3=0\) by multiplication.
The truncated exponential is their root product by expansion first
in characteristic zero.

The bracket-preserving map
\[
\theta(A,b,c)=(-A^{\mathsf T},-c,-b)
\]
is inner by comparison with a representative of minus one as in
\S\ref{curve}. On the natural space inverse transpose agrees with
bar for \(X,P\). Thus the composite of this map with Frobenius fixes
the two induced operators and \(N\), and Lang descent applies to the
whole pair. For a negatively exchanged pair \(b,c\) at original
indices \(j<k\), put \(b-c\) in slot \(j\) and \(rb-r^2c\) in
slot \(k\), keeping all indices. Multiply the Cartan basis by \(1+2r\).
In coordinates \(1,i,r,ir\) only Gaussian integers remain. Coefficient
convolution gives
\[
X_s^2=Y^3=(X_sY)^7=1,\qquad\tau=\operatorname{tr}((X_sY)^2Y)=-1-81i s^2.
\]
The nontrivial action of \(Y\) ensures exact orders. In the new basis
the constant vector \(b\) with entries \(-2i,-i,1\) at \(63,71,79\)
and zero elsewhere is fixed by \(X_sY\) identically. At zero the
traceless block contributes \(3^2+6-1=14\) fixed dimensions, the
two cube blocks twelve each by their seven-cycles. The seven-term sum
has constant rank 38.
\subsubsection{Integer tests}
Use the three minors of \S\ref{split} with this \(b\), pairing
the traceless block by trace and the cubes by duality. The lists in Appendix~\ref{data} give 248 cyclic words, 39 compression words, 38 pivot rows
and 37 columns and rows for the final minor. The words use at most
twelve \(X_s\)'s. Substitute the relation in all 248 coordinates,
without conjugating \(i\) in the adjoint. Use Gaussian elimination
over the Gaussian integers with exact division checked by
multiplication. The packing estimate of \S\ref{split} applies
with the same row bounds since multiplication by \(i\) already
permutes the two absolute coordinates. The gcd of products of the
three norms at \(s=1,-1\) is
\[
2^{1126}3^{7170}5^{159}7^{236}13\cdot29\cdot41^{41}53^{38}.
\]
This works for either root except at 41 and 53 in the stated range.
At these take \(i=9,23\), respectively, \(s=1\), and the 65
words in \S\ref{split}, using the first 38 independent
columns and the extra column at zero-based index 63. The column and
compression ranks are 38 and 37. Iterating the two generators from
\(b\) gives dimensions 247 and 248 at layers 22 and 23. The traces
are 8 and 44. An additional residue check at \(i=\pm469\bmod1009\)
on the six norms only checks implementation.
\subsubsection{Extensions}
Fix the successful choices and vary \(s\). The degrees of \(X_s,J,b\)
are at most \(2,12,0\). The signed minor argument bounds the losses by
\[
38\cdot36+37(38\cdot36+48)+248\cdot24=59712.
\]
The quadratic trace costs less than \(4\sqrt q\), and \(q\ge41^3\)
suffices. This proof requires the bar to fix \(i\).
\subsection{A direction meeting the seven-cycle}
\subsubsection{Changing the direction}
Let \(p\equiv11\bmod12,\ p\ge107\), retaining the undeformed
pair, and assume a prime-field solution of
\[
D^4+32D^2+243=0,\qquad B=-D^2-16.
\]
Then \(B^2=13\). Use \(h=1+2r\), so \(h^2=-3\); bar fixes
\(B,D\) and negates \(h\). To explain the choice, seek a trivector
proportional to \(v\wedge Xv\wedge t\) with
\(v=(1,1,1,1,1,1,1,a,b)\), \(Xt=t\).
Orthogonality of \(v\) to its conjugate and that of \(Xv\) gives
\[
a\bar a+b\bar b=-7,\qquad a+b+\bar a+\bar b=1.
\]
For \(l=a+b,\ z=h(a-b),\ n=l^2-l-14\) one rank-drop condition
in the orbit-sum equations is
\[
54n-(l-8)z^3+(6l^2-12l-36)z^2+3(l^3+12l^2-30l-158)z=0.
\]
Pairing with its conjugate under \(l\mapsto1-l,\ z\mapsto3n/z\)
suggests the factor \(4l^4-8l^3-90l^2+94l+523\) with
\(D=(2l-1)/h\) and the choice
\[
a=\frac{1+h(D+1)}4+\frac{(2B-5)D}{36},\quad b=\frac{1+h(D-1)}4-\frac{(2B-5)D}{36}.
\]
Only the explicit checks below are needed.
\subsubsection{Actual input}
Work over
\[
R=\mathbf Z[B,D]/(B^2-13,D^2+16+B),\qquad S=R[h]/(h^2+3).
\]
For the 84 triples, read the entries of \(u\) in order \(1,B,D,BD,h,Bh,Dh,BDh\).
\begin{verbatim}
-34 8 -14 0 18 0 -6 0
43 1 -3 1 -7 -1 3 -1
-43 -1 -3 1 -7 -1 -7 1
-33 3 -5 -1 -3 -3 -3 1
22 -2 -10 2 8 -4 4 0
-24 12 -1 1 18 0 -3 1
-15 -6 -3 2 13 -2 -1 0
33 -3 11 1 -25 -1 1 -1
24 -12 0 0 0 0 0 0
22 -2 10 -2 -28 -4 4 0
12 -6 6 0 -24 -6 2 0
49 -2 1 4 -19 -4 9 -2
0 0 18 0 -40 2 0 0
-43 -1 3 -1 7 1 -7 1
-55 5 -3 -1 11 -1 -5 1
0 0 -6 0 8 -4 2 0
-18 9 -2 -1 -10 5 -8 1
-27 0 -11 2 27 0 -7 0
10 4 4 -2 -4 2 6 0
10 4 -4 2 4 -2 6 0
43 1 -5 1 15 -3 3 1
43 1 5 -1 -15 3 3 1
34 -8 -4 2 4 -2 6 0
-6 3 -11 2 14 -7 5 0
12 -6 3 -1 -14 -2 1 -1
-15 -6 5 -2 -21 6 1 0
-54 0 -5 -1 0 0 -9 1
-43 -1 5 -1 -15 3 -3 -1
-44 4 0 0 0 0 -8 0
33 -3 -11 -1 25 1 1 -1
21 3 1 -1 -7 -1 1 -1
-44 4 2 -2 -14 -2 -8 0
-42 -6 0 0 6 6 -4 0
-31 -7 -11 1 25 1 -3 1
43 1 3 -1 7 1 3 -1
21 3 -1 1 7 1 1 -1
21 3 1 -1 -7 -1 1 -1
34 -8 -4 2 4 -2 6 0
34 -8 4 -2 -4 2 6 0
0 0 6 0 -8 4 2 0
-55 5 3 1 -11 1 -5 1
-27 0 11 -2 -27 0 -7 0
-18 9 2 1 10 -5 -8 1
-21 -3 1 -1 -7 -1 -1 1
-12 6 0 0 -4 2 -4 0
-12 6 -2 2 18 0 -4 0
22 -2 -10 2 8 -4 4 0
55 -5 -3 -1 11 -1 5 -1
-1 5 -11 1 7 1 1 1
-34 8 14 0 -18 0 -6 0
-44 4 -2 2 14 2 -8 0
21 3 -1 1 7 1 1 -1
-31 -7 11 -1 -25 -1 -3 1
-42 -6 0 0 -6 -6 -4 0
12 -6 -6 0 24 6 2 0
22 -2 -10 2 28 4 4 0
0 0 -18 0 40 -2 0 0
49 -2 -1 -4 19 4 9 -2
44 -4 0 0 0 0 8 0
54 0 4 2 4 -2 6 0
10 4 16 0 -26 4 4 0
-10 -4 16 0 -26 4 -4 0
-54 0 4 2 4 -2 -6 0
24 -12 0 0 0 0 0 0
22 -2 10 -2 -8 4 4 0
-33 3 5 1 3 3 -3 1
-15 -6 3 -2 -13 2 -1 0
-24 12 1 -1 -18 0 -3 1
-21 -3 -1 1 7 1 -1 1
-55 5 -3 -1 11 -1 -5 1
-22 2 -10 2 8 -4 -4 0
12 -6 -2 2 18 0 4 0
12 -6 0 0 -4 2 4 0
-1 5 11 -1 -7 -1 1 1
34 -8 4 -2 -4 2 6 0
54 0 -5 -1 0 0 9 -1
15 6 5 -2 -21 6 -1 0
-12 6 3 -1 -14 -2 -1 1
6 -3 -11 2 14 -7 -5 0
-43 -1 -5 1 15 -3 -3 -1
43 1 -3 1 -7 -1 3 -1
43 1 3 -1 7 1 3 -1
32 2 -12 2 18 0 2 0
32 2 12 -2 -18 0 2 0
\end{verbatim}
Set
\[
Z=\tfrac32\operatorname{ad}(u-\bar u^*),\qquad X_s=(1+s Z+s^2 Z^2/2) X,\qquad P_s=X_sY.
\]
For all two- and four-index sets the Pl\"ucker relations evaluate
to zero. Indeed the test sums the signed products obtained by moving
one index from the four-set to the two-set, with repeated indices zero.
At any nonzero minor the other columns can be reconstructed by
one-column replacements, proving decomposability; zero gives the
identity. The mixed bracket with \(\bar u^*\) vanishes and \(Z^3=0\).
This proves group membership as before. Negative interchange
followed by Frobenius fixes the triple of operators \(X,Y,Z\), so
again one conjugation suffices.
\subsubsection{Order and trace tests}
Use the same paired bases and Cartan multiplier \(h\). In the
resulting ring \(R\), \(N=2Z\) is divisible by two and \(N^2\)
by eight. Put \(N_j=P^jNP^{-j}\). Multiplication gives
\[
NX+XN=0,\qquad \sum_{j=0}^6 N_j=0,\qquad\sum_{0\le i<j\le6}[N_i,N_j]=0,\qquad [[N_i,N_j],N_k]=0.
\]
For the last test it suffices to take the first index zero and
the second \(1,2,3\), by translation and skew symmetry. Over the
rationals the product of seven exponentials uses just their sum
and half-bracket sum. This proves integral polynomial identities
by truncation, and hence both required relations after reduction.
We find
\[
\tau=\mathrm{tr}(P_s^2Y)=-1+(25029-7047B)s^2,\qquad 25029^2-13\cdot7047^2=-4\cdot3^{14}.
\]
All products can be taken by reducing the defining quadratics after
each multiplication.
\subsubsection{Three minors}
Use \(b=Je_0\), the zeroth column. Again \(J\) has rank 38.
Use the quartic list of Appendix~\ref{data}. Take a cyclic basis, then 38 independent columns \(JS_wb\) and
one extra column, and the 37-minor of \(JAJ\) for the relation.
Lemma~\ref{comp} applies. Both \(J,b\) have degree at most twelve.
With at most twelve copies of \(X_s\) per word, the loss is at most
\[
38\cdot48+37(38\cdot48+48)+248\cdot36=80016
\]
and \(4\sqrt q\) more for the trace, sufficient from \(107^3\).
\subsubsection{Why four roots suffice}
At \(s=1,-1\) compute the three integral matrices in the basis
\(1,B,D,BD\), by taking the four columns of multiplication for
each entry. Their orders are 992, 152 and 148. Normalize the last
coefficient of the relation to one, clear denominators, and check
all rows; the denominator divides the second determinant. To
recover coefficients from transposed actions use the constant-term
pairing
\[
\operatorname{diag}\left(1,13,\begin{pmatrix}-16&-13\\-13&-208\end{pmatrix}\right),
\]
whose final block has determinant 3159. Check exact division and
all components. For the product \(H_s\) of absolute determinants,
with \(m=10344567111104298394871\), the result is
\[
\gcd(H_1,H_{-1})=2^{1080}3^{3207}7^{188}13^2\cdot23^{10}53^2\cdot607^2\cdot3163\cdot910443559\cdot1627808051\cdot m^2.
\]
Trial division to square root checks the smaller bases. All bases
are pairwise coprime. The nonsquare \(m\) has no prime divisor
through 21800000 and lies below its cube, hence is square-free.
No fourth power of a prime at least 107 divides the gcd.

Quadratic reciprocity makes three a square. A root \(D\) gives
four distinct roots \(\pm D,\pm9\sqrt3/D\), since the squared
roots have product 243 and discriminant 52. The ring splits into
four copies of \(\mathbb F_p\). If no root worked for one sample,
the direct sum of the three matrices would lose at least four
ranks. Subtracting integer lifts of pivot combinations would give
four rows divisible by \(p\), hence \(p^4\mid H_s\). This cannot
hold at both samples. This argument uses the cleared relation even
at denominator primes: a good 38-minor forces a one-dimensional
relation space and the 37-minor forces a nonzero relation. Its
last entry must then be nonzero, justifying normalization afterwards.
Examples of roots are \((p,D)=(467,23),(311,39),(251,87)\);
the actual choice must pass all three tests simultaneously.
In the absence of a root, all irreducible factors have even degree,
so odd extensions add no roots.

\section{Changing a block and descending a line in a quotient}\label{switch}

\begin{proposition}
Suppose \(p\ge107,\ p\equiv11\bmod12,\ p\bmod7\in\{3,5,6\}\),
\(f\) is positive and odd, and \(200000000\le q=p^f<2^{408}\).
Then \(E_8(q)\) is Hurwitz.
\end{proposition}

Here \(-7\) is a nonsquare. We vary the first block of
\S5.4 with a parameter \(t\). The seventh-power condition leaves a
binary quadratic in a two-dimensional quotient by simultaneous
conjugations fixing the second generator. We first descend a line in
this quotient and then select a parameter \(s\) on it. Only the last
count uses the lower bound on \(q\). The algebra also serves in
\S\ref{groups}.

\subsection{Preserving the triangle relations}
With columns numbered from zero put
\[
D=\tfrac12\begin{pmatrix}0&0&-1\\1&0&2\\0&1&1\end{pmatrix},\quad E=I-D^2,\quad G=\begin{pmatrix}1&2t&1+3t^2\\2t&1+3t^2&3t^2+4t\\1+3t^2&3t^2+4t&9t^2+2t+2\end{pmatrix}.
\]
On \(\operatorname{diag}(G,GE,a)\) consider
\[
B=\begin{pmatrix}D&E&0\\I&-D&0\\0&0&1\end{pmatrix},\quad C=\operatorname{diag}(-I_3,I_3,1).
\]
Since \(D^{\mathsf T}G=GD\) and \(E=I-D^2\), both are isometric
involutions. On the first six coordinates \(BC\) has characteristic
polynomial \(\Phi_7\), and it fixes the last line. Put
\(h=G^{-1}e_2,\ z=(I+D)^{-1}h,\ a=4h_2-2z_2\). For the first
coordinate vector \(u\) and \(w=(h,z,1)\), let \(A\) negate
\(\langle u,Bu,w\rangle\) and fix its orthogonal complement.
This three-space is \(B\)-stable since \(Bw=w\). Also \(w\) is
orthogonal to the first two vectors and has norm \(4h_2\). Set
\[
T_X=AB,\quad T_P=BC,\quad T_Y=AC.
\]
The negative spaces of \(A,C\) share \(u\). In its perpendicular,
\(Bu-tu,w\) are orthogonal and their projections to the negative
space of \(C\) are orthogonal with one quarter of the corresponding
norms. Indeed \((Du,u)=t,\ (Du,Du)=(1+3t^2)/4,\ h^{\mathsf T}Gh=h_2\).
Each vector with its projection spans a nondegenerate plane on which
\(AC\) has trace \(-1\) and determinant one. These orthogonal planes
account for both remaining negative directions of each involution.
Elsewhere \(AC\) is the identity. This proves the cubic relation.
The other two follow from \(AB=BA\) and the description of \(BC\).
We work where the indicated denominators and Gram determinants are
nonzero.

On the second seven-space take the cycle and involution of \S5.4,
scaling the circulant form by \(g\). Adjoin a trivial line after each
block, with coefficients \(d,c\) respectively. In order \(7+1+7+1\)
take \(v\) with components the last basis vector of the first block,
zero, the all-ones vector and one. Set
\[
x=1-a/(2h_2),\quad g=-a(1-x)/10,\quad b=7g,\quad c=-a-b,\quad d=\det(\operatorname{diag}(G,GE,a))\,g c.
\]
Then \((v,v)=(v,T_Xv)=0\), since the first and third components
pair with their images to give \(ax,-3g\). The unscaled circulant
has determinant \(64\), so the total determinant is \(64d^2g^6\).
Thus each nondegenerate rational fibre is split. Indeed two scaled
sets of squares of size \((q+1)/2\) sum to the whole field, giving a
zero of any nonsingular ternary form. After seven hyperbolic planes
the binary remainder has negative square determinant. We distinguish
the natural action \(T_X,T_P,T_Y\), the spin action \(X_S,P_S,Y_S\)
and the adjoint action \(X,P,Y\).

\subsection{An ordered hyperbolic basis and two polynomial spinors}
First adjoin \(r\) with \(r^2=-7\). Write \(e,e',l\) for the three
nonzero components of \(v\), embedded separately, and \(m\) for the
other trivial vector. With \(\delta=\det G\) use
\[
e_0=v,\quad f_0=(2l-v)/(2c),\quad e_1=be-ae'+8m/\delta,\quad f_1=(be-ae'-8m/\delta)/(-2abc).
\]
Here \(\det E=7/64\) gives \(64d/\delta^2=abc\). In each remaining
six-space use its operator \(R\) of order seven and form
\[
D_R=\sum_{i=1,2,4}(R^i-R^{-i}),\quad J_R=(I-R)_{[:,0:3]}.
\]
Take the columns of \((D_R+rI)J_R\) and adjust the columns with
\(-r\) to be dual. Indeed \(D_R\) is skew adjoint and squares to
\(-7I\) on the augmentation space. Use indices \(2,3,4\) then
\(5,6,7\), finding coordinates via \([D_RJ_R,J_R]\), supplemented
in the second block by the all-ones vector. On the first eight basis
vectors \(T_P\) is constant of determinant one. On the other eight
it acts by inverse transpose. Use its exterior lift \(F_P\) fixing the
vacuum. We take even masks in increasing order from 0 to 255, with
low bit \(e_0\). The adjoint basis consists of the 120 wedges of
\S5.1 followed by these 128 masks.

Here are arithmetic instructions over \(\mathbf Q(r)(t)\). Reduce
the resulting polynomial identities, avoiding any assumption about
pivots after specialization.
\begin{enumerate}
\item Orthogonalize four negative vectors from each seven-block.
Start with \(u+Bu,w\). For \(R_0=G_{0,*}(I-D)\) and
\(q_i=(R_0)_0 e_i-(R_0)_i e_0\), \(i=1,2\), append
\((-(I-D)q_i,q_i,0)\), subtracting from the second its projection
on the first. In the other block solve \( (T_X+I)x=0\) with pivots
in ascending order, using successive unit free coordinates and
orthogonalizing in this order. In hyperbolic coordinates clear
denominators and remove polynomial gcd and integer content jointly
from both components of each column. Up to signs the columns
\(m_0,\ldots,m_7\) have degrees \(2,20,3,6,7,20,20,20\).
\item Put \(N=\prod_i(m_i,m_i)\), \(D_X=c(m_7)\cdots c(m_0)\).
Then
\[
T_X=\prod_i\left(I-\frac{2m_i(m_i,-)}{(m_i,m_i)}\right),\qquad D_X^2=(N/256)I.
\]
Each Clifford factor acts by a negative reflection, so their product
intertwines the eight reflections. For \(\nu=N/256\) the natural
cubic relation gives \((D_XF_P)^3=\gamma I\), and comparison of
spin similitude factors gives \(\gamma^2=\nu^3\). The unique lift
\(F_X=(\nu/\gamma)D_X\) has \(F_X^2=(F_XF_P)^3=I\).
Equivalently divide by \(\alpha=\gamma/\nu\) with
\(\alpha^2=\nu\), a polynomial, using \(1/\alpha=256\alpha/N\).
Signs of the columns cancel. Multiplication gives \(\deg N=184\)
and \(N(0)\ne0\) supported at \(2,3,5,7\). These lifts satisfy
the form and intertwining requirements of \S5.1.
\item On the even half-spin space \(S\) put \(w_X=T_Xv\) and
\[
J_{P,S}=\sum_{i=0}^{6}P_S^i,\qquad M=\ker c(v)\cap\ker(1+X_S)\cap\ker J_{P,S}.
\]
The first kernel retains 64 masks containing bit zero. On these
columns stack \(J_{P,S},1+X_S\) in order. Put
\[
D_6=27t^6-36t^5-3t^4+14t^3+2t^2-2t-1=-\det G,\quad H_*=900375\,t(t-1)^4(6t^2-3t-2)D_6^3.
\]
For the two solutions \(U_0,\widehat U_1\), prescribe zero on
masks at least 231 except for rows \(231,235\) where we prescribe
\(H_*I_2\). Solve the remaining coordinates and put
\(U_1=\widehat U_1/t\), cancelling before evaluation at zero.
In ascending elimination there are 58 pivots and the first free
masks are \(231,235\). One can check the unit free coordinates at
\(t=2\bmod18013\) with either root for \(r\).
\end{enumerate}
Both components of the columns are integral polynomials of degrees
at most 27 and 26 after cancellation. To check, scale the seven-term
orbit by \(14^8\) since the first eight columns of \(T_P\) only need
denominator 14. The orbit sums vanish. The eight Clifford factors
applied from right to left give eigenvalue \(-\alpha\) on each column.
For a cross multiplication use mask 5, with input degrees \(26,25\)
and output degrees \(118,117\). The square identity and the cubic
at zero decide the sign.

\subsection{A correction in degree two}
For \(u\in M\), intertwining and \(X_Su=-u\) give \(c(w_X)u=0\).
Put
\[
R(u)=\tfrac12\sum_{i<j}[P_S^iu,P_S^ju]\quad(0\le i<j\le6).
\]
All terms contain the wedge position of \(v\), so their brackets
lie in \(v\wedge(v^\perp/\langle v\rangle)\). The vanishing orbit
sum makes \(R\) invariant under cyclic shift. Only the coordinates
of \(v\wedge e_1,v\wedge f_1\) remain. The required correction is
\[
R(u)+k J_P(v\wedge w_X)=0.
\]
Here \(J_P(v\wedge w_X)=v\wedge\sum_i T_P^i w_X\). When the
\(e_1\) coordinate of \(w_X\) is nonzero, \(k\) is unique if it
exists. For coordinates proportional to \(x_1,y_1\), pairing \(R\)
with \(f_0\wedge(x_1e_1-y_1f_1)\) gives the sole quadratic
obstruction. When it vanishes take
\[
X_s=\exp(s\,\operatorname{ad}u+s^2\operatorname{ad}(k v\wedge w_X))X,\qquad P_s=X_sY.
\]
In the \(2H_0\)-grading spinors killed by \(c(v)\) have degree one,
and \(v\wedge(v^\perp/\langle v\rangle)\) has degree two and
commutes with both layers. In this two-step group the seven
conjugates contribute the orbit sum in degree one and the sum of
corrections plus \(R(u)\) in degree two. This follows by expanding
the exponentials through degree four or reducing the two-step
product law from characteristic zero. Since \(X\) negates both
terms, \(X_s^2=Y^3=P_s^7=1\). Membership follows from \S5.2.

Put \(W=NT_Xv\), and divide its \(e_1,f_1\) entries by their
common integral polynomial gcd to obtain \(x_1,y_1\). For
\(U=\lambda U_0+\mu U_1\) set \(b_i=14^8P_S^iU\). Extract the
coefficients of \(\lambda^2,\lambda\mu,\mu^2\) in
\[
\sum_{j=1}^6\beta\!\left(c(f_0)c(x_1e_1-y_1f_1)\sum_{i<j}b_i,b_j\right)
\]
Their rational parts vanish. On dividing the \(r\)-components by
the common factor below and taking signs to give constant terms
\(8,-8,-16\), the three polynomials in ascending order are
\[
\begin{aligned}A&=(8,-16,-130,12,1366,1563,-5301,-4968,9153,3402,-5103),\\B&=(-8,-72,222,1708,3094,-6045,-16866,14553,20412,-17010),\\C&=(-16,-8,608,2018,-101,-11475,-1395,24570,-14175).\end{aligned}
\]
The factor removed is
\[
2^{31}3^{2}5^{4}7^{22}\,t(6t^2-3t-2)(9t^3-3t^2-3t-1) D_6^4(t-1)^5(t+1)^{10}(3t-2)^{14}.
\]
Direct multiplication yields
\[
B^2-4AC=(6t^2-3t-2)^2 F(t),
\]
\[
\begin{aligned}F(t)&=(1269t^6-2088t^5+681t^4+172t^3+16t^2-34t+4)\\&\quad{}\times(1701t^6-504t^5-1671t^4-168t^3+464t^2+222t+36).\end{aligned}
\]
The only primes in the resultant of \(F,F'\) are
\(2,3,5,7,23,29,37,47,157,2953,159302497\).
The last three are 1 modulo 12. The leading coefficient
\(3^8\cdot7\cdot47\) survives, so \(z^2=F(t)\) is geometrically
irreducible with two branches over zero. The coordinates contain
\(r\), and we still have to find the constant twist.

\subsection{Conjugation and rational null lines}
If \(a\in\ker c(v)\) is \(Y_S\)-fixed, then both \(a,X_Sa\)
are killed by \(c(v),c(w_X)\) since \(T_Yv=w_X\).
Thus \((1-X_S)a=(1-P_S)a\) belongs to \(M\).
Simultaneous conjugation by \(\exp(s\operatorname{ad}a)\) adds
this direction to the first-order term and changes the second
only by a multiple of \(v\wedge w_X\). Indeed the bracket of spinors
annihilated by both wedge operators has only this coordinate.
For any \(u\in M\) conjugation preserves the first possible
nonzero coefficient of \(P_s^7-I\), in degree two. A correction
changes it only in \(J_P(v\wedge w_X)\). Applying the functional
killing that direction proves the quadratic is unchanged.
Consequently conjugation directions lie in its radical. Lifts of
one quotient vector give conjugate pairs and scaling reparametrizes
the line.

Let \(B_0\) be the image from the other half-spin space of
\[
(1-X_S)(1+Y_S+Y_S^2)c(v)c(Yv)c(Y^2v).
\]
The three vectors are mutually orthogonal and singular by
\(v\perp T_Yv,\ T_Y^3=1\). The Clifford factors anticommute and
square to zero, and their common kernel is \(Y_S\)-stable.
Thus the image consists of conjugation directions. We verify the
quotient at zero before passing to an open set.
\begin{enumerate}
\item In the stack on 64 masks use minors of size 58. For the
map defining \(B_0\) take size four, numbering the opposite masks
by toggling bit zero of the ordered even masks. At \(107,179,191\)
select pivot columns as in \S5.6 and then pivot columns of the
transpose of that submatrix for rows. With common denominators
cleared take norms of the corresponding integral numerators.
The gcd over the three trials after removing \(2,3,5,7\) is,
respectively, \(113^4,1\). Since \(113\not\equiv11\bmod12\),
\(\dim M\le6,\ \dim B_0\ge4\).
\item Set \(u_*=(U_0(0)-U_1(0))/188160\), where
\(188160=2^8\cdot3\cdot5\cdot7^2\). Conjugate \(r\mapsto-r\)
and return to the given basis to get \(u_*'\). Two hyperbolic
pairs stay fixed and six augmentation directions exchange maximal
singular spaces, preserving orientation. Normalize the projective
spin intertwiner by sending the vacuum to mask 252 (bits 2 through
7), killed by all new contractions. Extend by the column rule of
\S5.1. In each augmentation part with \(L=D_RJ_R\) and Gram
matrix \(H_R\), the dual coefficients of \(L-rJ_R\) are
\[
(L+rJ_R)^{\mathsf T}H_R(L-rJ_R)=L^{\mathsf T}H_RL+7J_R^{\mathsf T}H_RJ_R+r(J_R^{\mathsf T}H_RL-L^{\mathsf T}H_RJ_R).
\]
Take the actual coordinates of \(w_X\) for \(x_1,y_1\).
With adjoint form \(G_L\), put
\(Q(u)=2G_L(R(u),f_0\wedge(x_1e_1-y_1f_1))\).
Pairing the unscaled seven terms gives
\[
Q(u_*)=Q(u_*')=0,\qquad Q(u_*+u_*')-Q(u_*)-Q(u_*')=-7247757312\,r/35.
\]
The numerator norm is \(2^{56}3^6\cdot7\). Thus the two columns
are independent modulo the radical. Together with the rank bounds
this proves \(\dim M=6,\dim B_0=4\), with nonsingular quotient.
At zero Frobenius interchanges the two null lines.
\item The same rank bounds hold on an open set by the minors.
Away from the common factor and discriminant in \S7.3 the form on
\(U_0,U_1\) has rank two, proving the same quotient dimension.
The removed factor contains \(t\), which is why the cross term at
zero had to be computed separately.
\end{enumerate}

\begin{lemma}\label{twist}
At a good rational \(t\) both null lines are rational precisely
when \(-7F(t)\) is a nonzero square.
\end{lemma}
\begin{proof}
Choose a rational hyperbolic basis of compatible orientation at a
rational point. The order-seven lift is fixed by its seventh power,
the involution lift by the cubic relation. These signs are unique.
Over the function field one can already descend the unordered
pair of lines. Indeed over the algebraic closure an oriented basis
change lifts as in \S5.1, uniquely up to scalar, so the projective
intertwiners satisfy the descent identity.

Over \(\mathbf F_q(r)(t)\) the two lines are given by \(z^2=F(t)\).
The original square class divided by \(F(t)\) becomes a square
there. Since \((a+rb)^2\in\mathbf F_q(t)\) implies \(ab=0\)
for \(a,b\in\mathbf F_q(t)\), the ratio is a square or \(-7\)
times a square. The ranks and nonzero cross term at zero give a
local basis with unit discriminant, so the cover is unramified
there. As \(F(0)=144\) is also a unit, the rational function
whose square occurs in the ratio is a unit there. The interchange
at zero selects the nonsquare class. The same unit argument at
every good fibre gives \(z_0^2=-7F(t)\).
\end{proof}

\subsection{Generation minors at a geometric point}
At \(t=0\) the reflection and exterior products give trace \(-8\)
for \(F_XF_P\) on the whole exterior algebra and cube one.
On the adjoint module the orbit sum has trace \(7\cdot38\).
For \(U_0(0)-U_1(0)\) the \(v\wedge e_1\) entry gives
\[
k=-19826343936000\,r,\qquad k(u_*)=-560r.
\]
The scale factor is \(188160^2\). Using the recurrence of \S5.2
for \(L_0,L_1,L_2\), with \(D_i=L_iY\), gives for \(u_*\)
\[
[s^2]\operatorname{tr}(P_s^2Y)=\operatorname{tr}((D_1^2+D_0D_2+D_2D_0)Y)=-368640/7.
\]
For the same minors and selection rules as in \S\S5.5--5.6
use auxiliary primes 107 and 179. The first column of the sum is
available, both final words have exponents \((3,-2,3,-3)\), and
cyclicity takes one enlargement. The norm bit lengths are
\begin{center}\small\begin{tabular}{cccc}\toprule
\(s\) & Independence & Kernel minor & Cyclicity\\\midrule
1 & 9493 & 325244 & 33521\\
2 & 10075 & 360460 & 34417\\
\bottomrule\end{tabular}\end{center}
The gcd of the two row products is
\[
2^{19607}3^{220}5^{2014}7^{5154}43^{10}47^{18}61^{18}.
\]
Thus some choice has nonvanishing minors and trace coefficient in
each target characteristic over the field containing \(r\).
This point is only a geometric witness.

\subsection{Choosing both parameters over the original field}
Fix a surviving set of minors. Assign weights 1 and 6 to \(t,z\).
Reduction by \(z^2=F(t)\) does not increase weight. Take
\[
\tilde u=2C U_0+(-B+(6t^2-3t-2)z)U_1.
\]
At \(t=0,z=-12\) this equals \(-32(U_0-U_1)\). Its weight is at
most 36. In \(W=NT_Xv\) the eight reflections give \(\deg N=184\),
\(\deg W_1=186\) for its \(e_1\) entry with \(W_1(0)\ne0\),
and \(\deg W\le196\). Multiply the direction by \(W_1\) and
scale by a constant to get \(u_*\) at the witness. The resulting
\(u\) has weight at most 230. The correction is minus the first
bracket coordinate divided by \(7W_1\) times \(v\wedge W\).
The denominator cancels, leaving weight at most
\(72+186+196=454\le460\). The exponential costs at most 920.

The eight degrees sum to 98. For natural and spin \(X\) with
denominator \(N\) the numerator degrees are at most 196, using
the reciprocal eigenvalue in the spin case. On the adjoint module
\(X,Y\) have denominator \(N^2\), with both degrees at most 400.
For fixed sample \(s\), \(X_s\) has weight at most 1320 and
\(P_s\) at most 920 since \(P\) is constant. Adjoint inversion
preserves these bounds. The seven-term sum \(J\) costs 5520.

Here \(J/7\) is idempotent along the deformation, so its
rank is constant in \(s\). At \(s=0\) the matrix of \(P\) is
constant in \(t\), and the characteristic-zero trace calculation
in \S7.5 gives rank 38. Thus every minor of order 39 vanishes
identically after clearing denominators. A surviving minor of
order 38 supplies the reverse bound at the chosen point. Clearing the five
possible \(X\) denominators even for shorter words gives entry bound
\[
H=2\cdot5520+5\cdot1320+12\cdot920=28680.
\]
Using maximal minors for the relation, the product of three
numerators and the quadratic trace coefficient costs at most
\[
38H+37\cdot39H+248(2\cdot5520+1320)+5000=45545360.
\]
Both cyclic minors need only the 38 columns and one enlargement by
\(P_s^j X_s V\). The trace uses two \(P_s\)'s and one \(Y\).
The product survives at the chosen point even though the two-column
description degenerates there, since the direction and correction
specialize polynomially. Taking the norm in \(z\) loses at most
\(91090720\) values of \(t\).

Reserve 50000 further values. In the size-58 minor only spin \(X\)
varies. In the size-four minor two Clifford columns vary with
cost 200 each, since \(T_Yv=T_Xv,\ T_Y^2v=T_P^{-1}T_Xv\).
The other three spin factors cost 400 each. These minors exclude
at most \(58\cdot400+4\cdot1600=29600\) values, even over the
algebraic closure. Factoring the norms and the fractions of
\S7.1, the remaining denominators, degeneracy loci and tests are
covered by \(t,t\pm1,3t-2,6t^2-3t-2,\det G,9t^3-3t^2-3t-1,
9t^3-9t^2-t+3,N,W_1,C,F\), of total degree below 1000.
The normalized spin lift can be selected by its nonzero square
without fixing one coordinate for every \(t\).

The smooth model of \(z_0^2=-7F(t)\) branches at twelve simple
roots and is unramified at infinity. Its genus is five by
Riemann--Hurwitz \cite{rh}. The Weil bound \cite[p.~468]{aubry}
gives at least \(q+1-10\sqrt q\) points. Removing at most two at
infinity and twelve branch points leaves pairs over at least
\[
\frac{q-13-10\sqrt q}{2}\ \ge\ \frac{q-12-11\sqrt q}{2}>91140720\qquad(q\ge200000000)
\]
values of \(t\). Choose one outside all exclusions. By
Lemma~\ref{twist} the chosen quotient line has a rational
representative, obtained by setting its first nonzero coordinate
to one in a rational basis. Lift it by rational elimination in
\(M\). The unique correction is rational. This lift differs from
the geometric column by scaling and an element of \(B_0\). Hence
the rational family still has a geometric point satisfying the
minor tests and still has nonconstant word trace.

The adjoint \(2H_0\)-grades are \(-2,-1,0,1,2\). The undeformed
\(P\) fixes \(e_0,f_0\) on the natural module and preserves grades.
The \(s^j\) coefficient of \(P_s\), and likewise of \(P_s^2\),
raises grades by \(j\). Thus terms with \(j>4\) vanish and
\[
\deg_s\operatorname{tr}(P_s^2Y)\le 4.
\]
Changing representatives only rescales the parameter and conjugates
pointwise. Since conjugation can depend on \(s\), transport the
38 input vectors at the geometric point alone, then freeze them
and take their \(J(s)\)-images for \(V(s)\). Reselect nonzero
minors at the point. Their coefficients may be geometric, since
degree still bounds the number of rational zeros. As in \S5.6
at most \(184692\) values are lost to the minors and fewer than
\(8\sqrt q\) to proper subfields. The sum is less than \(q\).
One rational parameter therefore passes all tests with full trace
field. Sections 5.3 and 1 give generation, hence also exact orders.

\section{Partition of the remaining fields below two hundred million}\label{sieve}
Suppose \(p\ge107,\ p\bmod84\in\{47,59,83\}\), the exponent
is odd, \(q<200000000\), and the quartic \(F_4\) of \S6.2
has no prime-field root. The first possible prime is 131.
Even its fifth power exceeds the bound. Sieve by Eratosthenes,
crossing out multiples of each surviving integer starting at its
square. On the indicated residues test the degree of
\(\gcd(F_4,D^p-D)\) using binary powering modulo \(F_4\).
Equivalently test the squares \(D^2=-16\pm\sqrt{13}\) when
available. Of 1385013 primes, 346473 have a root.

Of the eleven primes in these classes with cubes below the bound,
\(251,311,467\) have a root. The remaining cubic fields have
\[
p\in\{131,167,227,383,419,479,503,563\}.
\]
These eight additional fields need a full trace field check, even
though we will also use their prime fields.

For the prime fields use the following ordered parameters:
\[
-\tfrac12,\ \tfrac12,\ -2,\ 2,\ -\tfrac13,\ \tfrac13,\ -3,\ 3,\ -\tfrac14,\ \tfrac14,\ \tfrac32,\ -\tfrac58,\ \tfrac37,\ -\tfrac1{10},\ \tfrac18,\ -\tfrac15,\ -\tfrac32.
\]
At \(t=a/b\) let \(W=b^{12}F(t)\) with \(F\) from \S7.3.
Use the first index passing the nonvanishing test in \S9.1 and
\(W^{(p-1)/2}=-1\). The resulting partition is
\begin{center}\begin{tabular}{lrl}\toprule
Selection & Primes & Test\\\midrule
\(p\le184692\), all indices&1564&\S9.5\\
\(p>184692\), indices 11--17&1021&\S9.5\\
\(p>184692\), indices 1--10&1035955&\S10\\\bottomrule
\end{tabular}\end{center}
\[
1385013-346473=1038540=2585+1035955.
\]
For set equality keep the least successful index for each prime
and list failures separately (there are none). Merge the sorted
prime lists of the certificates, requiring each prime once and
matching every index. Cubes are compared separately.

Section~9 constructs actual pairs. In \S10 one geometric sample
per group works after reduction because the relevant denominators
and numerator norms are nonzero \emph{modulo every assigned prime}.
The direction survives modulo conjugation and its line descends.
A degree bound on the bad points then gives one parameter satisfying
the order, irreducibility and field tests simultaneously.

\section{Eight cubic fields and 2585 prime fields}\label{direct}
\subsection{Two finite sets}
We start over the prime field on a common orthogonal space of
dimension 16 and deform the involution after a spin lift. For cubic
fields the deformation parameter generates the extension, and we
test the trace of the resulting pair. For prime fields the
parameter is one and two compressed operators suffice.

\begin{theorem}\label{cubics}Let
\[
\mathcal P_3=\{131,167,227,383,419,479,503,563\},\qquad p\in\mathcal P_3,\qquad K=\mathbf F_{p^3}.
\]
There exist \(X_s,Y\) in the split group \(G=E_8(K)\) with
\[
|X_s|=2,\qquad |Y|=3,\qquad |X_sY|=7,\qquad \langle X_s,Y\rangle=G.
\]
\end{theorem}
The weight and root lattices coincide, so these are exact orders
in the group itself. To verify exhaustion, consider odd \(f\) with
\[
p\ge107,\qquad p\bmod84\in\{47,59,83\},\qquad q=p^f<200000000,
\]
and no root of \(Z^4+32Z^2+243\). For \(f>1\) we must have
\(f=3\) since \(107^5>200000000\). As
\(584^3<200000000<585^3\), trial division up to the square root
on the specified residues in \([107,584]\) followed by
\[
0\notin\{z^4+32z^2+243\bmod p:0\le z<p\}
\]
gives exactly \(\mathcal P_3\).

For \(131\le p<200000000\) in the same residue classes, write
\((-16+w)^{(p-1)/2}=a_p+b_pw\) in
\(\mathbf F_p[w]/(w^2-13)\). The quartic has a root precisely
when \((a_p-1)^2-13b_p^2=0\). Indeed \(-16\pm w\) are the
two nonzero candidates for the square of a root, and the roots
of \(x^{(p-1)/2}=1\) over the algebraic closure are precisely
the nonzero squares of the prime field. With binary powering and
\[
(a,b)(c,d)=(ac+13bd,ad+bc)
\]
the surviving counts in the three residue classes are respectively
346019, 346316 and 346205. Take the first successful parameter in
\[
-\tfrac12,\ \tfrac12,\ -2,\ 2,\ -\tfrac13,\ \tfrac13,\ -3,\ 3,\ -\tfrac14,\ \tfrac14,\ \tfrac32,\ -\tfrac58,\ \tfrac37,\ -\tfrac1{10},\ \tfrac18,\ -\tfrac15,\ -\tfrac32.
\]
In ascending coefficient order put
\[
\begin{aligned}F_1&=[4,-34,16,172,681,-2088,1269],\\F_2&=[36,222,464,-168,-1671,-504,1701],\\A_t&=[8,-16,-130,12,1366,1563,-5301,-4968,9153,3402,-5103],\\C_t&=[-16,-8,608,2018,-101,-11475,-1395,24570,-14175].\end{aligned}
\]
Require \(F_1F_2\) to be a nonsquare and the following product
to be nonzero:
\[
\begin{aligned}&A_tC_t\,t(t^2-1)(3t-2)(6t^2-3t-2)\\&\quad\cdot(9t^3-3t^2-3t-1)(9t^3-9t^2-t+3)\\&\quad\cdot(27t^6-36t^5-3t^4+14t^3+2t^2-2t-1).\end{aligned}
\]
Evaluate from the highest coefficient by Horner's rule, checking
\((F_1F_2)^{(p-1)/2}=-1\). All parameter denominators are smaller
than \(p\). Number the first success \(j(p)\) starting at one. Set
\[
\mathcal P_1=\{p\text{ surviving the quartic test}:
 p\le184692\ \text{or}\ j(p)>10\}.
\]
The group counts for \(p\le184692\) are
\[
(780,396,209,77,47,24,15,10,3,2,0,0,1,0,0,0,0),
\]
of total 1564, including 134699 in group 13. For \(p>184692\)
the counts in groups 11 to 17 are
\[
(544,259,124,58,26,9,1),
\]
of total 1021. Thus \(|\mathcal P_1|=2585\), leaving 1035955
primes for \S10. In increasing order \(983,2243,2687,3659\)
have positions \(12,23,30,42\) in \(\mathcal P_1\), counted once.

\begin{theorem}\label{primepoints}
For each \(p\in\mathcal P_1\) there exist \(A,Y\) in \(E_8(p)\) with
\[
|A|=2,\qquad |Y|=3,\qquad |AY|=7,\qquad \langle A,Y\rangle=E_8(p).
\]
\end{theorem}

\subsection{Orthogonal input and hyperbolic basis}
Matrices act on columns. For cubic fields use
\[
K=\mathbf F_p[S]/(S^3-S-d),\qquad s=S\bmod(S^3-S-d).
\]
Trial of \(i^3-i\bmod p\), \(0\le i<p\), misses the indicated
\(d\) in each case, proving irreducibility. Read triples in the
basis \(1,s,s^2\). The following prime-field entries fix the block
parameter \(t\), direction \(\lambda\) and correction \(k\).
\begin{center}\small\begin{tabular}{cccccc}\toprule
\(p\) & \(p^3\) & \(d\) & \(t\) & \(\lambda\) & \(k\)\\\midrule
131 & 2248091 & 1 & 65 & 40 & 43\\
167 & 4657463 & 11 & 84 & 70 & 24\\
227 & 11697083 & 4 & 113 & 91 & 111\\
383 & 56181887 & 2 & 191 & 70 & 240\\
419 & 73560059 & 2 & 209 & 17 & 216\\
479 & 109902239 & 2 & 239 & 65 & 294\\
503 & 127263527 & 3 & 252 & 479 & 406\\
563 & 178453547 & 2 & 188 & 77 & 453\\
\bottomrule\end{tabular}\end{center}
These are also the first eight primes of \(\mathcal P_1\), with
the same first successful \(t\) used in the prime fields.
All basis changes and lifts are over the prime field.

\paragraph{First seven-space.} Number from zero and put
\[
D=\tfrac12\begin{pmatrix}0&0&-1\\1&0&2\\0&1&1\end{pmatrix},\quad E=I_3-D^2,\quad G_t=\begin{pmatrix}1&2t&1+3t^2\\2t&1+3t^2&3t^2+4t\\1+3t^2&3t^2+4t&9t^2+2t+2\end{pmatrix}.
\]
With \(e_j^{(m)}\) the standard column in dimension \(m\), take
\[
h=G_t^{-1}e_2^{(3)},\qquad z=(I_3+D)^{-1}h,\qquad a=4h_2-2z_2,\qquad Q_1=\operatorname{diag}(G_t,G_tE,a).
\]
\[
B_1=\begin{pmatrix}D&E&0\\I_3&-D&0\\0&0&1\end{pmatrix},\qquad C_1=\operatorname{diag}(-I_3,I_3,1).
\]
Write \(e=e_0^{(7)},\ w=(h,z,1)^{\mathsf T}\) in block notation,
\(U_1=[e,B_1e,w]\). Set
\[
A_1=I_7-2U_1(U_1^{\mathsf T}Q_1U_1)^{-1}U_1^{\mathsf T}Q_1.
\]
Thus \(A_1\) negates the indicated three-space and fixes its
perpendicular. As \(G_tD=D^{\mathsf T}G_t,\ E=I_3-D^2\), the
involutions \(B_1,C_1\) are isometries. Also \(B_1w=w\), so
\(A_1,B_1\) commute. The involution and order-seven blocks are
\(A_1B_1,B_1C_1\), with product \(A_1C_1\).

\paragraph{Second seven-space and trivial lines.}
For \(Te_i^{(7)}=e_{i+1\bmod 7}^{(7)}\) take
\[
Q_2=3I_7-T-T^{-1}-T^2-T^{-2}+T^3+T^{-3},
\]
\[
A_2=\begin{pmatrix}0&1&-1&0&1&0&-1\\1&0&-1&0&1&0&-1\\0&0&0&-1&0&1&-1\\0&0&0&0&-1&1&0\\0&0&0&0&-1&0&0\\0&0&0&1&-1&0&0\\0&0&-1&1&0&-1&0\end{pmatrix}.
\]
With \(g=-a^2/(20h_2),\ c_*=-a-7g,\ \delta=(\det Q_1)gc_*\)
the form, involution and element of order seven are
\[
\begin{aligned}Q&=\operatorname{diag}(Q_1,\delta,gQ_2,c_*),\\ X_0&=\operatorname{diag}(A_1B_1,1,A_2,1),\\ P_0&=\operatorname{diag}(B_1C_1,1,T,1).\end{aligned}
\]
Stack \(e_6^{(7)},0,\mathbf1_7,1\) to obtain \(v\).
Then \(P_0v=v\) and \(v,X_0v\) span a totally isotropic plane.
Take a matrix with columns \(R_i\) satisfying
\[
R^{\mathsf T}QR=H=\begin{pmatrix}0&I_8\\I_8&0\end{pmatrix},\qquad R_0=v,\qquad \langle R_0,R_1\rangle=\langle v,X_0v\rangle,
\]
The plane condition permits adjustment of the second column by the
first. Put
\[
T_X=R^{-1}X_0R,\qquad T_P=R^{-1}P_0R,\qquad T_Y=T_XT_P.
\]
Check these equations, \(T_X^2=T_Y^3=T_P^7=I_{16}\) and
\(T_X,T_P\in\operatorname{SO}(H)\) in every row, testing existence
of each inverse and nonvanishing of all denominators.

\paragraph{Basis selection.}
Use the matrices in \S9.6 for the first eight primes in both
calculations. Otherwise set \(b(v_1,v_2)=v_1^{\mathsf T}Qv_2\).
At step \(0\le j<8\) project the sixteen standard columns in
order to the perpendicular of the hyperbolic pairs already taken:
\[
z\longmapsto z-\sum_{i<j}\bigl(b(z,b_i)a_i+b(z,a_i)b_i\bigr).
\]
Set \(a_0=v,\ a_1=X_0v\). From \(j=2\) take the first nonzero
isotropic projected column. Failing that, orthogonalize nonzero
projections in order, skipping zero remainders and taking the
first nonzero isotropic remainder. If three anisotropic orthogonal
columns are reached first, or two at exhaustion, call them
\(q_0,q_1,q_2\) or \(q_0,q_1\). Try \(0\le\ell<\min(p,10000)\)
in order, setting
\[
h'=-\frac{b(q_0,q_0)+\ell^2 b(q_2,q_2)}{b(q_1,q_1)},\qquad r=(h')^{(p+1)/4}.
\]
With only two columns omit the \(q_2\) term and try only zero.
All primes are \(3\bmod4\). At the first equality \(r^2=h'\)
take \(a_j=q_0+r q_1+\ell q_2\).

For \(b_j\) rescan the projections. At \(j=0\) let \(h\) be the
first nonzero position of \(QX_0v\), replacing each \(z_h\) by
\(z_h-b(z,X_0v)/(QX_0v)_h\) to keep \(a_1\) perpendicular
to the first pair. Choose the first column pairing nontrivially
with \(a_j\), rescale to \(b(z,a_j)=1\), and put
\[
b_j=z-\tfrac12 b(z,z)a_j,\qquad R=[a_0,\ldots,a_7,b_0,\ldots,b_7].
\]
These bounded loops succeed on all the specified inputs.

\subsection{Spin lifts and the degree-two term}
Use the basis \(e_0,\ldots,e_7,f_0,\ldots,f_7\) of \(W\) with
Gram matrix \(H\). For \(U=\langle e_0,\ldots,e_7\rangle\)
write \(\mathcal S=\bigwedge U\), with even part \(\mathcal S^+\).
Use left exterior multiplication and contraction, so
\[
c(a)c(b)+c(b)c(a)=H(a,b)I.
\]
Order the wedges \(e_I\) internally by increasing index and the
basis by increasing \(\sum_{i\in I}2^i\). On even masks take
\[
\beta(e_I,e_J)=[J=I^c]\,(-1)^{\sum_{i\in I}i}.
\]
The operator \(a\wedge b\) sends \(z\) to \(H(b,z)a-H(a,z)b\)
on \(W\), and acts on spinors by
\[
\rho(a\wedge b)=c(a)c(b)-\tfrac12 H(a,b)I.
\]
Order \(L=\bigwedge^2W\oplus\mathcal S^+\) with lexicographic
wedges first, starting at \(e_0\wedge e_1\). Give it the orthogonal
sum \(\mathcal B\) of \(\frac12\operatorname{tr}_W(D_1D_2)\)
and \(\beta\). Use matrix commutator on the first part, \(\rho\)
for its action on the second, and define the spinor bracket by
\[
\mathcal B([u_1,u_2],D_1)=\beta(\rho(D_1)u_1,u_2)
\]

\begin{lemma}
This gives the split adjoint model. Suppose \(T_*\in\operatorname{SO}(W,H)\)
and \(F_*\) preserves parity on \(\mathcal S\), with
\[
F_*c(a)=c(T_*a)F_*
\]
for each basis vector \(a\). If \(\bigwedge^2 T_*\oplus F_*|_{\mathcal S^+}\)
preserves \(\mathcal B\), it belongs to \(E_8\), and to \(E_8(K)\)
when its entries are in \(K\).
\end{lemma}
\begin{proof}
To specify the relative sign, use \(H_i=e_i\wedge f_i\) with
dual coordinates \(\varepsilon_i\). The 112 nonzero wedge weights
are \(\pm\varepsilon_i\pm\varepsilon_j\) for \(i<j\).
The 128 spin weights are \(\frac12\sum_i(2[i\in I]-1)\varepsilon_i\).
Use simple roots
\[
\tfrac12(\varepsilon_0-\varepsilon_1-\varepsilon_2-\varepsilon_3-\varepsilon_4-\varepsilon_5-\varepsilon_6+\varepsilon_7),\quad \varepsilon_0+\varepsilon_1,\quad \varepsilon_{i+1}-\varepsilon_i\quad(0\le i\le5).
\]
Their Gram matrix is the Cartan matrix of type \(E_8\) with
determinant one. Root spaces are one-dimensional. Exterior
multiplication and contraction give skew adjointness of the spin
action. Weight addition gives zero off the roots for nonopposite
pairs, and the pairing gives the coroot multiple for opposite pairs.
For the remaining integer check use simple-root coordinates and
\[
\mathcal E=\{(0,2),(2,3),(1,3),(3,4),(4,5),(5,6),(6,7)\}.
\]
The lattice sign is
\[
\epsilon(r,s)=(-1)^{\sum_i r_i s_i-\sum_{(i,j)\in\mathcal E}r_j s_i}.
\]
Start with the indicated basis vectors for the simple roots.
For each higher positive \(r=\alpha_i+s\) take the least possible
\(i\) and set the sign so that
\([E_{\alpha_i},E_s]=\epsilon(\alpha_i,s)E_r\).
Choose negative vectors to give negative coroots on opposite pairs.
Now loop over the \(240^2\) ordered pairs. All 13440 root sums give
\[
[E_r,E_s]=\epsilon(r,s)E_{r+s}.
\]
Here \(\epsilon(r,-r)=-1\), as required. This finite check can use
twice the spin action in integers and gives a split Chevalley basis.

Over the algebraic closure factor \(T_*\) into special orthogonal
root elements. For distinct nondual basis vectors \(a,b\),
\(1+\xi(a\wedge b)\) lifts by \(1+\xi c(a)c(b)\).
Clifford multiplication gives the intertwining identity and the
induced action on \(L\) is the corresponding root element of
\(E_8\). The quotient of two intertwiners centralizes all wedges
and contractions. They generate the full matrix algebra by
projecting to the vacuum and obtaining all matrix units. Hence the
quotient is scalar, necessarily \(\pm1\) by the form. The sign
negating just the spin part is the torus character from the
index-two inclusion of the \(D_8\) root lattice. Both choices
therefore belong to the group. Rational entries give fixed points
of split Frobenius.
\end{proof}

For \(T=T_Y,T_P\) solve \(c(Tf_i)w_\varnothing=0\) for a nonzero
vacuum image, then use \(w_I=c(Te_i)w_{I\setminus\{i\}}\) for
\(i=\min I\). Normalize the full traces to \(-8,4\), respectively.
Set \(F_X=F_P F_Y^2\). For each \(i=X,Y,P\) verify
\[
T_i^{\mathsf T}HT_i=H,\qquad \det T_i=1,\qquad F_i c(a)=c(T_i a)F_i\quad(a=e_j,f_j,\ 0\le j<8).
\]
Check also zero cross-parity blocks and preservation of the sum
form. This gives prime-field elements
\[
X=\bigwedge^2T_X\oplus F_X|_{\mathcal S^+},\qquad Y=\bigwedge^2T_Y\oplus F_Y|_{\mathcal S^+}.
\]
Check \(X^2=Y^3=I\) and \(P=XY=\bigwedge^2T_P\oplus F_P|_{\mathcal S^+}\)
before deformation.

\paragraph{Choosing the direction.}
Use \(+\) for even restriction and put
\[
\mathcal U=\{u\in\mathcal S^+:c(e_0)u=c(e_1)u=0,\ (X_++I)u=0,\ \sum_{i=0}^6P_+^i u=0\}.
\]
Only subsets containing both 0 and 1 occur. In the full even
space put \(\mathcal D=(I-X_+)\ker(Y_+-I)\), containing the
first-order terms from conjugation along \(Y_+\)-fixed vectors.
Append an ordered kernel basis to generators of \(\mathcal D\),
keeping columns increasing the rank. On the eight rows above,
\[
\dim\mathcal U=6,\qquad \dim(\mathcal U+\mathcal D)-\dim\mathcal D=2.
\]
Use leftmost pivots and successive unit free coordinates to specify
the retained \(u_0,u_1\). With \(b_2=e_0\wedge e_1\) and
\(u=xu_0+yu_1\), the equation in \(\bigwedge^2 W\) is
\[
\tfrac12\sum_{0\le i<j\le6}[P_+^iu,P_+^ju]+k\sum_{i=0}^{6}(\bigwedge^2T_P)^i b_2=0.
\]
Indeed in the product of seven conjugates the linear sum vanishes,
so ordered cross terms plus half the individual squares give the
half-bracket sum. In the eight rows verify all coordinates for
\(x=1,y=\lambda\).

For the remaining primes solve first on the 32 even masks containing
0 and 1 and re-embed in 128 coordinates. Again two columns survive.
Denote the negative of the first term by \(E(u)\), the coefficient
column of \(k\) by \(d'\), and set
\[
C_0=E(u_0),\quad C_2=E(u_1),\quad C_1=E(u_0+u_1)-C_0-C_2,\quad C(x,y)=x^2C_0+xyC_1+y^2C_2.
\]
Check \(d'\ne0\) and let \(h\) be its first nonzero index.
In coordinate order take the first nonzero binary quadratic
\[
C(x,y)_j d'_h-C(x,y)_h d'_j.
\]
Try roots at \(x=1\) in increasing least nonnegative order of
\(y\), then \((0,1)\) if the \(y^2\) coefficient vanishes. Check
both signs from the square-root power in \S9.2, counting a double
root once. For each point set \(k=C(x,y)_h/d'_h\) and take the
first passing \(C(x,y)=E(u)=kd'\), \(u\ne0\).
The same rule yields the eight stated parameters. At 131 with
\(t=65,k=43\) the ordered 32 entries are
\[
\begin{aligned}(&125,93,42,87,4,10,20,48,63,89,85,102,40,46,30,58,\\ &129,23,74,7,54,41,68,119,6,94,1,40,0,0,0,0).\end{aligned}
\]

\paragraph{Exact relations.}
With \(N=\operatorname{ad}u,\ D_2=\operatorname{ad}(k b_2)\)
take \(s\) above in the cubic case and 1 otherwise. Define
\[
X_s=\left(\sum_{\substack{i,j\ge0\\i+2j\le4}}\frac{s^{i+2j}}{i!j!}N^iD_2^j\right)X,\qquad P_s=X_sY.
\]
In the \(H_0+H_1\) grading the adjoint degrees range from \(-2\)
to 2, \(u\) has degree one and degree two consists just of the
root line of \(b_2\). Thus \(N,D_2\) commute and \(N^iD_2^j=0\)
for \(i+2j>4\). Multiplying the degree-one root elements in
order gives logarithm with linear term \(su\) and quadratic term
\(s^2/2\) times the sum of pairwise brackets. A degree-two root
element adjusts the latter to \(s^2k b_2\). The resulting exponential
is exactly the displayed truncation with invertible denominators,
proving membership over the stated field.

For \(N\) use \(D'\mapsto-\rho(D')u\) and its negative adjoint
in the reverse direction. For \(D_2\) take the wedge derivation
from \(f_1\mapsto k e_0,\ f_0\mapsto-k e_1\) and the spin
action \(\rho\). Compute \(L_j=\sum_{i+2h=j}N^iD_2^hX/(i!h!)\)
from \(L_0=X,L_1=NX\) by
\[
jL_j=NL_{j-1}+2D_2L_{j-2}\qquad(2\le j\le6),
\]
with \(L_5=L_6=0\). In the cubic case \(s^3=s+d\) gives
\[
X_s=(L_0+dL_3)+s(L_1+L_3+dL_4)+s^2(L_2+L_4).
\]
In prime fields use \(A=X_1=\sum_{j=0}^4L_j,\ Z=AY\).
In each field multiply to obtain \(P_s\) and check the square,
cube and seventh power entrywise, finding a nonidentity entry for
each matrix. In the prime case the checks include
\[
A^2=Y^3=Z^7=I_{248},\quad A,Y,Z\ne I_{248},\quad A^*=A,\quad Y^*=Y^{-1},
\]
where the star is the bilinear adjoint. Thus all three orders
are exact. The quadratic equation serves to select candidates.

\subsection{Self-adjoint compression in the cubic fields}
For \(\Gamma=\langle X_s,Y\rangle\) on \(L_K\) set
\[
J=I+P_s+\cdots+P_s^6,\qquad V_0=JL_K.
\]
Then \(J^*=J,\ J^2=7J\). Thus \(J/7\) projects orthogonally to
the nondegenerate \(V_0\). Adjoints are bilinear throughout.

\begin{lemma}\label{cubiccomp}
Suppose \(b\in V_0\) is cyclic on \(L_K\) for \(K\Gamma\).
If a self-adjoint element \(A\) in the image of the group algebra
has \(\ker(JA|_{V_0})=Kb\), the module is absolutely irreducible.
\end{lemma}
\begin{proof}
Extend scalars, preserving the ranks. For \(v,w\in V_0\),
\[
\mathcal B(JAv,w)=7\mathcal B(Av,w)=7\mathcal B(v,Aw)=\mathcal B(v,JAw).
\]
A proper submodule \(Z\) misses \(b\), so \(JA\) acts injectively
and hence surjectively on \(JZ\subseteq Z\). Thus \(b\perp JZ\)
and \(Jb=7b\) gives \(b\perp Z\). The orbit spans, so \(Z=0\).
\end{proof}

Take \(V\) from the following inclusive zero-based columns of \(J\):
\[
0,\ 1,\ 7,\ [15,27],\ [29,40],\ 46,\ 57,\ 67,\ 76,\ 84,\ [92,96].
\]
Let \(b\) be the first column. Take \(C\) to consist of the first
248 columns of
\[
[V,\ X_sV,\ P_sX_sV,\ P_s^2X_sV,\ \ldots,\ P_s^6X_sV].
\]
Encode \(2,-2,3,-3\) by the letters \(\mathtt{a,b,c,d}\)
respectively. Interpret a sequence by
\[
w=X_sP_s^{a_1}X_sP_s^{a_2}X_s\cdots P_s^{a_h}X_s,
\]
with empty sequence \(X_s\). Read the 39 words \(w_i\) by rows.
\begin{center}\small\begin{tabular}{rl}\toprule
Indices & Exponents\\\midrule
1--9 & empty, \texttt{a c ab ac bc cc cd dc}\\
10--21 & \texttt{aba abc acc adc cab cba cbc ccb ccc ccd cdc dcc}\\
22--30 & \texttt{abab abac abcb abcc abdc acba acbc accc acdc}\\
31--39 & \texttt{adbc adcb adcc addc cabd cbac cbad cbcc cbcd}\\\bottomrule
\end{tabular}\end{center}
Put \(S_i=w_i+w_i^{-1}, D_b=[JS_1b,\ldots,JS_{38}b]\). Solve
\[
D_b\mathbf c=-JS_{39}b,\qquad c_{39}=1,\qquad A=\sum_{i=1}^{39}c_i S_i.
\]
Each \(S_i\), hence \(A\), is self-adjoint. For \(Z_A=JAV\)
all eight computations give
\begin{center}\begin{tabular}{lrrrrr}\toprule
Rank & \(J\) & \(V\) & \(C\) & \(D_b\) & \(Z_A\)\\\midrule
Over \(K\)&38&38&248&38&37\\
After restriction of scalars&114&114&744&114&111\\\bottomrule
\end{tabular}\end{center}
The first column of \(Z_A\) is zero. Thus \(V\) is a basis
matrix for \(V_0\), which by \(D_b\) lies in the span of the orbit
of \(b\). The rank of \(C\) gives cyclicity and the last column
of the table gives the kernel in Lemma~\ref{cubiccomp}.

Equivalently work with \(V^{\mathsf T}G_LS_iV\) for Gram matrix
\(G_L\), since
\[
V^{\mathsf T}G_L Jv=7V^{\mathsf T}G_L v.
\]
Pairing with \(V\) is invertible on \(V_0\), so the first 38
first columns determine the relation to the last, with the same
kernel and rank. The last word has sequence \((3,-2,3,-3)\).

\begin{proof}[Proof of Theorem~\ref{cubics}]
On the same pair compute
\[
B=P_s^2Y,\qquad M=2^{15}|\mathrm{GL}_5(2)|=2^{15}\prod_{i=0}^4(32-2^i)=327659028480.
\]
\begin{center}\small\begin{tabular}{ccc}\toprule
\(p\) & \(\operatorname{tr}_{L_K}(B)\) & \((B^M)_{00}\)\\\midrule
131 & 100,29,6 & 42,108,74\\
167 & 90,151,15 & 70,42,164\\
227 & 99,126,32 & 223,103,58\\
383 & 296,53,309 & 173,34,177\\
419 & 324,112,44 & 29,180,29\\
479 & 211,287,344 & 436,267,279\\
503 & 258,232,415 & 195,143,16\\
563 & 144,423,113 & 545,363,502\\
\bottomrule\end{tabular}\end{center}
Both columns use \(1,s,s^2\). The linear trace coordinates are
nonzero, so the trace generates the extension of prime degree.
The constant term of the power entry is never one. Thus \(B^M\ne I\),
also excluding subgroups of \(2^{5+10}.\mathrm L_5(2)\) of ambient
order \(M\). The other local group \(5^3.\mathrm L_3(5)\) has
no factor seven. Membership, exact orders, absolute irreducibility
and the full trace field now give the assertion by \S1.
\end{proof}

For a check by restriction of scalars use multiplication by \(s\):
\[
R_s=\begin{pmatrix}0&0&d\\1&0&1\\0&1&0\end{pmatrix}.
\]
Here \(R_s^3=R_s+dI_3\). With coefficients grouped in three blocks
replace \(a+bs+cs^2\) by \(aI_3+bR_s+cR_s^2\), giving
\[
\widehat X_s=\sum_{j=0}^4 R_s^j\otimes L_j,\qquad \widehat Y=I_3\otimes Y.
\]
Check the orders in dimension 744. Replace each column \(v\) by
the three long columns for \(v,sv,s^2v\), so ranks triple and
the relation is tested in all three coordinates. Take the nine
block traces of size 248 and read the first column of their
three-by-three matrix. The whole trace would lose the desired
information by taking the field trace. Binary powering gives
the constant coefficient in the top left entry. Alternatively
evaluate quadratic matrix polynomials at \(0,1,-1,2,-2\), multiply,
and invert the five-point Vandermonde matrix. Reduce the resulting
\(A_0,\ldots,A_4\) to
\[
(A_0+dA_3,\ A_1+A_3+dA_4,\ A_2+A_4).
\]
For powering, update just the first column with each selected power
and square the full base. Obtain inverse words by reversing and
negating exponents.

\subsection{Two cyclicity tests in prime fields}
For \(p\in\mathcal P_1\) return to \(A=X_1,Z=AY\). Use
\(J=\sum_{i=0}^6Z^i,\ \pi=J/7,\ U=\operatorname{im}J=L^Z\).
The projection is self-adjoint. Take the first independent columns
of \(J\) from left to right as \(V\). Form
\[
\begin{aligned}M&=\pi A|_U,\qquad L_j=\pi AZ^j A|_U\quad(j=2,3),\\ H_1&=M+L_2+2L_3,\qquad K_1=L_3+2L_2.\end{aligned}
\]
These are group algebra operations. For \(n=\dim U\) let \(b\)
be the first coordinate vector in this basis and put
\[
\mathcal K(T,w)=[\,w,Tw,\ldots,T^{n-1}w\,].
\]
\begin{lemma}\label{doublecyc}
Suppose \(R_b=\mathcal K(H_1,b)\) is invertible and let \(f\)
be the unique polynomial of degree below \(n\) satisfying
\(f(H_1)b=K_1b\). Suppose \(D_0=K_1-f(H_1)\) has rank \(n-1\)
and for a nonzero \(a_0\in\ker D_0^{\mathsf T}\) the matrix
\(\mathcal K(H_1^{\mathsf T},a_0)\) is invertible. If
\(\mathcal V=[V,AV,ZAV,\ldots,Z^6AV]\) has rank 248, the pair
acts absolutely irreducibly.
\end{lemma}
\begin{proof}
Over the algebraic closure a proper common invariant subspace of
\(H_1,K_1\) misses \(b\) by cyclicity. Hence \(D_0\) acts bijectively
on it and \(a_0^{\mathsf T}\), then all \(a_0^{\mathsf T}H_1^j\),
annihilate it. Left cyclicity makes it zero. For a group submodule
\(W'\), \(\pi W'=W'\cap U\) is common invariant. If it is \(U\),
the columns of \(\mathcal V\) give \(W'=L\). Otherwise \(W'\perp U\)
by self-adjointness of the projection, hence \(W'\perp Z^jAU\),
and the same columns give \(W'=0\).
\end{proof}

In every row \(n=38\). For \(T=A,AZ^2A,AZ^3A\) solve
\(7VC_T=JTV\) on the first independent rows of \(V\), then check
all 248 rows. This gives \(M,L_2,L_3\). Compute the left kernel from
\[
D_0R_b=K_1R_b-\mathcal K(H_1,K_1b)
\]
Right multiplication here is invertible. Normalize the unique free
coordinate to one for \(a_0\), and recover \(D_0\) with \(R_b^{-1}\).
Record in order
\begin{enumerate}
\item \(r_1=\det R_b\).
\item \(r_2\), the determinant after deleting the first column of
\(D_0\) and the row at the first nonzero coordinate of \(a_0\).
Together with \(D_0b=0\) this tests rank 37.
\item \(r_3=\det\mathcal K(H_1^{\mathsf T},a_0)\).
\item \(r_4\), the signed product of pivots of \(\mathcal V^{\mathsf T}\),
zero if any pivot is missing.
\end{enumerate}
Scan columns left to right, exchanging the first available nonzero
row with the current row and including its pivot before normalization
and the sign of the swap. Eliminate below. The 304 columns of
\(\mathcal V\) need not begin with 248 independent ones.
All four residues are nonzero for every prime. For comparison the
first and last least nonnegative rows are
\[
\begin{array}{r|rrrr} p&r_1&r_2&r_3&r_4\\\hline 131&74&44&125&27\\ 199105763&131677268&117987614&9605156&146427133 \end{array}
\]
The test uses all 2585 calculations. A separate reflection-based
check of the first three determinants and the last rank covers only
seven examples.

\begin{proof}[Proof of Theorem~\ref{primepoints}]
The trace field is automatic. By the lift, the order checks and
Lemma~\ref{doublecyc}, the pair generates an absolutely irreducible
triangle subgroup \(\Gamma\). For clarity we give the local exclusion
in \S1 which avoids computing the large power in every row. The
remaining possibilities are subgroups of
\[
5^3\mathbin{.}\mathrm L_3(5),\qquad K=2^{5+10}\mathbin{.}\mathrm L_5(2)
\]
The first has order prime to seven since 5 has order six modulo seven.
In the second group \(K\) let \(N_2\) be the displayed normal
2-group and \(C_2=\{x\in Z(N_2):x^2=1\}\). It is nontrivial
elementary abelian and normal. If \(\Gamma\le K\), it acts
transitively on the nonzero character spaces of \(C_2\) by
irreducibility, so their number \(m\) divides 248. One space would
make \(C_2\) scalar, impossible since the only invertible scalar
preserving the nonzero bracket is one and the action is faithful.

The nontrivial permutation action of \(K\) factors through the
simple quotient \(\mathrm L_5(2)\), since \(N_2\) centralizes
\(C_2\). This quotient acts faithfully and contains order 31.
Thus \(m\ge31\), so \(31\mid m\) as \(m\mid8\cdot31\).
Transitivity forces the projection of \(\Gamma\) to contain an
element of order 31. Since 2 has order five modulo 31, this element
has zero fixed space on \(V_5=\mathbf F_2^5\) and its dual.

Write \(x,y,z\) for the projections of \(A,Y,(AY)^{-1}\).
Their fixed dimensions are at least \(3,1,2\) by \((x-I)^2=0\)
and the orbit lengths two and three of nontrivial third and seventh
roots. For \(xyz=1\) use
\[
V_5\xrightarrow{d}(x-I)V_5\oplus(y-I)V_5\oplus(z-I)V_5\xrightarrow{m_0}V_5,
\]
\[
d(v)=((x-I)v,(y-I)v,(z-I)v),\qquad m_0(u,v,w)=u+xv+xyw.
\]
The map \(d\) is injective. Any functional annihilating the image
of \(m_0\) is fixed successively by \(x,y,z\), so \(m_0\) is
surjective. Since \(m_0d=0\), the middle space has dimension at
least ten. This bounds the fixed sum by five, contradicting six.
Recognition in \S1 completes the proof.
\end{proof}

\subsection{Hyperbolic matrices for the first eight primes}
Read each matrix in the prime field with the first eight columns
paired in order with the last eight. The tests in \S9.2 verify
them directly. With these bases the preceding algorithms recover
the spin matrices, corrections and compressed relations.
\par\medskip\noindent\begin{minipage}{\linewidth}
\[
p=131
\]
\begin{verbatim}
0 68 114 102 27 34 1 101 0 122 103 26 30 62 22 49
0 82 33 123 21 41 59 64 0 124 12 93 67 121 119 9
0 8 42 73 54 68 2 71 0 19 60 52 60 124 44 98
0 115 121 40 108 2 7 107 0 110 98 83 44 59 23 42
0 127 29 14 44 127 72 123 0 93 4 129 10 6 22 18
0 94 15 70 31 43 8 36 0 107 115 84 100 60 23 30
1 0 0 0 0 0 0 0 45 0 0 0 0 0 0 0
0 0 106 70 106 52 8 52 0 0 114 84 54 64 85 4
1 22 6 57 33 95 91 32 86 78 46 16 4 78 75 52
1 22 113 41 21 127 5 62 86 78 124 23 74 52 92 75
1 21 39 34 71 98 119 26 86 3 37 67 88 109 78 23
1 22 125 17 59 115 67 30 86 78 85 99 27 47 37 5
1 21 121 104 33 91 77 54 86 3 98 20 4 52 33 44
1 22 89 92 12 17 13 71 86 78 71 58 61 122 130 87
1 21 112 107 120 8 101 43 86 3 29 76 86 42 93 37
1 23 8 22 28 90 92 12 86 22 105 105 55 14 3 116
\end{verbatim}
\end{minipage}\par\medskip
\par\medskip\noindent\begin{minipage}{\linewidth}
\[
p=167
\]
\begin{verbatim}
0 42 42 149 83 48 62 102 0 104 157 77 134 3 45 106
0 101 108 76 132 20 165 126 0 99 146 46 28 43 144 72
0 133 1 165 102 61 44 67 0 102 70 157 52 56 5 86
0 119 146 40 104 110 144 103 0 72 33 151 135 159 85 28
0 138 17 11 48 153 134 20 0 127 21 166 150 8 125 107
0 154 29 112 101 22 139 139 0 103 26 153 155 46 159 3
1 0 0 0 0 0 0 0 70 0 0 0 0 0 0 0
0 0 36 101 132 42 145 100 0 0 15 50 76 136 158 99
1 35 164 157 42 54 51 131 97 31 124 43 62 16 15 106
1 35 83 70 65 66 132 69 97 31 132 33 88 137 124 19
1 34 78 48 102 155 82 152 97 116 116 161 79 94 61 115
1 35 23 13 123 104 23 46 97 31 107 61 110 9 139 96
1 34 140 52 156 16 46 133 97 116 114 77 111 117 162 81
1 35 12 17 92 164 141 120 97 31 5 144 104 72 4 70
1 34 131 34 39 99 138 52 97 116 152 121 153 129 43 138
1 36 29 14 70 62 7 117 97 113 26 40 159 15 76 133
\end{verbatim}
\end{minipage}\par\medskip
\par\medskip\noindent\begin{minipage}{\linewidth}
\[
p=227
\]
\begin{verbatim}
0 132 144 76 164 56 118 99 0 125 193 41 226 74 63 218
0 146 97 201 147 172 103 223 0 11 21 207 78 130 80 21
0 8 82 211 73 36 11 15 0 161 201 75 48 80 154 205
0 211 49 88 49 129 139 3 0 33 217 197 92 114 221 91
0 223 201 173 198 183 202 176 0 65 47 125 153 158 99 43
0 158 51 204 77 197 116 73 0 43 161 108 197 135 186 94
1 0 0 0 0 0 0 0 78 0 0 0 0 0 0 0
0 0 112 64 161 66 80 18 0 0 42 114 6 103 44 141
1 38 58 28 24 224 121 64 149 177 192 135 89 16 70 44
1 38 43 127 56 88 116 114 149 177 158 134 132 173 36 91
1 37 205 195 57 53 40 46 149 23 162 170 183 25 43 78
1 38 95 162 154 18 122 116 149 177 64 19 136 97 222 92
1 37 127 105 35 28 34 102 149 23 76 109 196 50 215 109
1 38 14 104 225 46 188 73 149 177 62 15 125 147 83 14
1 37 78 125 147 132 175 196 149 23 86 173 6 106 35 211
1 39 142 122 113 203 30 146 149 104 110 118 88 22 6 68
\end{verbatim}
\end{minipage}\par\medskip
\par\medskip\noindent\begin{minipage}{\linewidth}
\[
p=383
\]
\begin{verbatim}
0 236 229 78 236 320 58 241 0 367 320 189 307 75 197 181
0 250 365 180 250 326 16 291 0 22 81 171 296 232 160 182
0 8 76 204 28 12 299 100 0 185 124 347 361 314 309 2
0 367 245 346 220 223 156 185 0 66 178 69 358 329 224 303
0 379 174 228 6 358 140 85 0 208 42 257 154 15 32 108
0 262 181 233 265 280 269 104 0 164 255 338 320 234 309 210
1 0 0 0 0 0 0 0 371 0 0 0 0 0 0 0
0 0 374 284 241 61 2 183 0 0 328 315 272 199 178 241
1 64 282 92 54 348 362 331 12 119 319 334 196 379 126 62
1 64 271 129 208 221 368 34 12 119 39 77 145 368 359 25
1 63 220 51 72 162 111 363 12 171 238 360 6 350 264 379
1 64 135 129 133 91 376 29 12 119 59 77 43 365 145 27
1 63 86 11 339 48 13 169 12 171 100 348 124 323 55 213
1 64 190 380 369 276 222 190 12 119 310 114 318 38 76 236
1 63 329 1 75 285 95 68 12 171 53 345 102 314 243 356
1 65 221 331 75 308 269 117 12 67 159 61 102 381 168 323
\end{verbatim}
\end{minipage}\par\medskip
\par\medskip\noindent\begin{minipage}{\linewidth}
\[
p=419
\]
\begin{verbatim}
0 260 396 80 131 33 161 52 0 177 95 147 108 304 249 250
0 274 58 181 354 38 160 390 0 280 302 55 391 185 401 199
0 8 357 91 259 158 136 122 0 58 65 361 60 262 278 232
0 403 84 346 319 332 145 23 0 2 385 245 411 273 314 95
0 415 379 232 392 165 261 166 0 210 96 82 332 378 257 205
0 286 26 1 366 240 414 275 0 69 189 71 278 290 103 387
1 0 0 0 0 0 0 0 144 0 0 0 0 0 0 0
0 0 329 318 97 150 376 88 0 0 216 371 75 140 73 222
1 70 328 97 377 125 144 2 275 96 386 183 117 373 150 302
1 70 408 86 356 13 33 377 275 96 194 240 385 10 366 173
1 69 395 115 13 36 213 340 275 358 309 204 293 60 324 202
1 70 12 394 277 45 359 312 275 96 55 320 216 64 52 304
1 69 165 392 327 87 248 397 275 358 23 178 376 12 67 267
1 70 191 378 415 88 362 318 275 96 212 22 71 330 344 196
1 69 221 66 335 106 147 213 275 358 140 77 234 188 17 308
1 71 391 18 73 177 32 277 275 253 151 21 66 140 417 104
\end{verbatim}
\end{minipage}\par\medskip
\par\medskip\noindent\begin{minipage}{\linewidth}
\[
p=479
\]
\begin{verbatim}
0 300 69 438 266 293 33 461 0 375 265 228 123 31 380 445
0 314 415 286 189 246 389 441 0 153 212 162 100 438 270 354
0 8 233 390 40 379 95 253 0 146 381 308 267 336 194 265
0 463 122 335 26 65 130 53 0 459 255 142 344 262 199 126
0 475 425 251 147 69 122 219 0 474 107 443 86 407 160 453
0 326 167 111 277 473 49 267 0 168 86 317 361 455 179 205
1 0 0 0 0 0 0 0 464 0 0 0 0 0 0 0
0 0 70 452 181 41 224 336 0 0 429 376 335 433 60 40
1 80 202 349 26 146 153 236 15 100 61 125 383 221 369 87
1 80 213 13 464 433 164 100 15 100 190 227 387 193 309 124
1 79 72 281 325 337 122 122 15 458 17 43 237 179 254 81
1 80 13 347 207 13 172 267 15 100 196 348 120 170 335 87
1 79 331 399 356 306 76 443 15 458 311 298 12 59 86 473
1 80 264 108 299 201 205 295 15 100 222 412 333 344 387 264
1 79 345 188 244 3 3 197 15 458 301 114 315 334 8 364
1 81 390 147 171 260 432 250 15 221 132 135 474 47 194 321
\end{verbatim}
\end{minipage}\par\medskip
\par\medskip\noindent\begin{minipage}{\linewidth}
\[
p=503
\]
\begin{verbatim}
0 433 6 393 111 157 222 480 0 313 168 437 280 298 132 196
0 279 414 151 154 100 308 27 0 398 313 493 393 350 20 426
0 168 356 245 50 39 100 257 0 116 307 147 108 388 209 478
0 80 38 315 43 452 28 302 0 289 386 439 43 131 392 80
0 442 411 425 323 4 79 74 0 50 45 351 432 236 137 406
0 300 206 22 242 441 168 229 0 455 107 120 104 308 5 479
1 0 0 0 0 0 0 0 125 0 0 0 0 0 0 0
0 0 308 19 337 179 257 137 0 0 243 378 159 384 475 452
1 107 433 474 408 133 188 306 378 3 242 482 57 500 60 321
1 107 330 298 318 313 465 407 378 3 440 25 111 260 132 329
1 106 166 455 312 157 448 491 378 144 389 104 14 477 176 411
1 107 119 46 87 394 59 219 378 3 494 68 149 216 23 241
1 106 81 147 367 198 213 398 378 144 108 436 484 226 311 324
1 107 14 453 269 449 445 261 378 3 354 276 241 167 255 117
1 106 289 0 412 476 224 382 378 144 50 0 457 335 264 327
1 108 357 50 351 48 181 145 378 365 476 227 393 131 375 417
\end{verbatim}
\end{minipage}\par\medskip
\par\medskip\noindent\begin{minipage}{\linewidth}
\[
p=563
\]
\begin{verbatim}
0 225 77 184 493 546 376 203 0 197 81 385 3 107 239 85
0 544 49 27 106 74 251 143 0 136 280 543 285 31 185 193
0 263 308 535 182 382 261 373 0 64 48 125 330 510 392 342
0 252 525 493 268 429 303 33 0 63 133 240 538 244 35 49
0 364 51 121 375 493 262 459 0 91 103 69 32 107 152 258
0 54 117 142 494 102 444 170 0 295 435 52 64 175 549 436
1 0 0 0 0 0 0 0 175 0 0 0 0 0 0 0
0 0 535 68 553 230 29 477 0 0 98 239 504 171 402 528
1 80 94 144 154 141 472 428 388 20 234 473 188 360 462 423
1 80 311 123 326 116 212 66 388 20 319 275 164 86 331 349
1 79 285 350 188 217 559 209 388 442 410 485 288 419 298 433
1 80 254 185 282 483 514 321 388 20 237 377 432 379 17 31
1 79 45 201 316 203 87 251 388 442 124 367 532 298 381 434
1 80 298 317 6 546 451 393 388 20 83 13 117 355 199 32
1 79 522 1 123 162 281 301 388 442 425 492 428 260 491 391
1 81 69 464 28 117 130 161 388 161 40 273 546 438 141 176
\end{verbatim}
\end{minipage}\par\medskip

\section{Ten specializations and their coverage}\label{groups}
\subsection{The sets of primes}
We distinguish a geometric witness, a rational line modulo
conjugation, and a rational point on a lifted line. In particular
the witness must first pass absolute irreducibility after reduction.
This will exclude pure conjugation as the source of the deformation.

\begin{theorem}\label{ten}
Let \(131\le p<200000000\) be prime, with \(p\bmod84\) in
\(\{47,59,83\}\) and \(D^4+32D^2+243\) rootless modulo \(p\).
If \(p>184692\) and the first successful parameter below is among
the first ten, \(E_8(p)\) has generators of orders two and three
with product of order seven. The range contains 1035955 primes.
\end{theorem}
In ascending coefficient order the normalizations are
\[
\begin{aligned}
F&=[4,-34,16,172,681,-2088,1269]\,[36,222,464,-168,-1671,-504,1701],\\
A&=[8,-16,-130,12,1366,1563,-5301,-4968,9153,3402,-5103],\\
B&=[-8,-72,222,1708,3094,-6045,-16866,14553,20412,-17010],\\
C&=[-16,-8,608,2018,-101,-11475,-1395,24570,-14175]
\end{aligned}
\]
and
\[
\begin{aligned}
E(t)={}&t(t-1)(t+1)(3t-2)(6t^2-3t-2)\\
&\cdot[-1,-3,-3,9]\,[3,-1,-9,9]\,[-1,-2,2,14,-3,-36,27].
\end{aligned}
\]
For \(t=a/b\) in lowest terms with \(b>0\), try
\[
-\tfrac12,\ \tfrac12,\ -2,\ 2,\ -\tfrac13,\ \tfrac13,\ -3,\ 3,\ -\tfrac14,\ \tfrac14,\ \tfrac32,\ -\tfrac58,\ \tfrac37,\ -\tfrac1{10},\ \tfrac18,\ -\tfrac15,\ -\tfrac32.
\]
Test \(b\ne0,\ E(t)A(t)C(t)\ne0\) and \(W^{(p-1)/2}=-1\)
for \(W=b^{12}F(t)\) modulo \(p\). Assign the first success.
The denominators of the model and the generation tests will be
verified separately.

The sieve of \S8 can also use the square-root test since
\((-16+\sqrt{13})(-16-\sqrt{13})=243\) is a nonzero square
for \(p\equiv11\bmod12\). Of the 1385013 primes, 346473 have
a root. There are no failures after the seventeenth parameter on
the remaining set. The small column counts \(p\le184692\).
The extremes refer to targets only.
\begin{center}\small\begin{tabular}{ccccccc}\toprule
Index & Parameter & \(W\) & Small & Targets & First & Last\\\midrule
1 & \(-1/2\) & -58751 & 780 & 518800 & 185183 & 199999607\\
2 & \(1/2\) & 5859649 & 396 & 258721 & 185099 & 199999103\\
3 & \(-2\) & 15934057024 & 209 & 129855 & 185051 & 199999691\\
4 & \(2\) & 1786810624 & 77 & 65016 & 184859 & 199991567\\
5 & \(-1/3\) & 55707264 & 47 & 32409 & 188291 & 199997339\\
6 & \(1/3\) & 170014464 & 24 & 15934 & 186227 & 199996403\\
7 & \(-3\) & 1832160334464 & 15 & 8249 & 187547 & 199996271\\
8 & \(3\) & 469233483264 & 10 & 3960 & 196187 & 199865399\\
9 & \(-1/4\) & 1726729225 & 3 & 1929 & 201599 & 199993643\\
10 & \(1/4\) & 221046025 & 2 & 1082 & 260651 & 199776587\\
\bottomrule\end{tabular}\end{center}
There are 1563 small primes here, and one more at index 13.
The large counts in the last seven groups are \(544,259,124,58,26,9,1\).
Together with the direct tests in \S9 this gives
\[
1564+1021+1035955=1038540.
\]
The threshold is strict. Cubic fields are counted separately.

\subsection{A common geometric witness for each parameter}
Use \(V_{16}\) and the two columns of \S7, with the factor \(t\)
already cancelled in \(U_1\). Put
\[
r^2=-7,\qquad z^2=W,\qquad K=\mathbb Q(r,z),\qquad\mathcal O=\mathbb Z[r,z].
\]
For all ten integers neither \(W\) nor \(-7W\) is a rational
square. Thus \(1,r,z,rz\) is an integral basis of this order,
which need not be maximal. Take \(v=e_0\) in hyperbolic coordinates.
On \(L=\bigwedge^2 V_{16}\oplus S\) use the lexicographic wedges,
then the increasing even masks. The Gram matrix \(G\) uses half
the trace of the natural product and pairs complementary masks
with coefficient \((-1)^{\sum_{j\in I}j}\) at mask \(I\).

Take \(P\) and the eight-reflection \(X\) of \S7, normalizing the
full spin trace of \(Y=XP\) to \(-8\). The seventh and cubic
relations uniquely determine the lift signs, so Frobenius preserves
them. On the natural space \(Pv=v\). Write \(w=Xv=Yv,\ h=v\wedge w\).
Set
\[
\lambda=2b^9C(t),\qquad \mu=-b^9B(t)+b(6a^2-3ab-2b^2)z,\qquad u=b^{27}(\lambda U_0(t)+\mu U_1(t))/g,
\]
where \(g\) is the positive gcd of all numerator coordinates in
the integral basis. The discriminant identity of \S7.3 implies
\(A\lambda^2+B\lambda\mu+C\mu^2=0\). With \(J_P=\sum_{i=0}^6P^i\)
the two-column equations give
\[
\begin{gathered}c(v)u=0,\qquad X_Su=-u,\qquad J_{P,S}u=0,\qquad R(u)+kJ_Ph=0,\\ R(u)=\tfrac12\sum_{i<j,\ 0\le i,j\le 6}[P_S^iu,P_S^ju].\end{gathered}
\]
The \(e_0\wedge e_1\) entry of \(J_Ph\) is \(7w_1\ne0\), so
\(k=-R(u)_{01}/(7w_1)\) uniquely. For a coordinate check
interchange the two hyperbolic halves by \(i\mapsto i^*\). Then
\[
2[x,y]_{ij}=-\big\langle(2c(e_{i^*})c(e_{j^*})-\delta_{i^*,j})x,y\big\rangle_S,\qquad i<j.
\]
Clear a common denominator \(D\), set \(u_i=DP_S^iu\), and
accumulate \(2[\sum_{i<j}u_i,u_j]\) to get \(4D^2R(u)\).
All 120 entries agree with \(-4D^2kJ_Ph\) in every group.

Put
\[
X_s=\exp(s\operatorname{ad}u+s^2\operatorname{ad}(kh))X,\qquad P_s=X_sY.
\]
Both terms change sign under \(X\). The first-degree orbit sum
vanishes and the correction cancels the degree-two half-bracket sum.
Thus \(X_s^2=Y^3=P_s^7=1\). With \(N=\operatorname{ad}u\) and
\(D'=\operatorname{ad}(kh)\), use \(E_0=I\) and
\(iE_i=NE_{i-1}+2D'E_{i-2}\) through degree four, taking negative
indices as zero. The five grades give degree at most four also for
the inverses. We first certify \(s=1\) geometrically.

\subsection{Integral norms and reduction}
For \(d=A_0+rB_0+zC_0+rzD_0\) the two orders of quadratic norm give
\[
\begin{aligned}
N(d)&=(A_0^2-7B_0^2-W(C_0^2-7D_0^2))^2+28(A_0B_0-WC_0D_0)^2\\
&=(A_0^2+7B_0^2+W(C_0^2+7D_0^2))^2-4W(A_0C_0+7B_0D_0)^2.
\end{aligned}
\]
For each target prime both \(-7\) and \(W\) are nonsquares by
reciprocity and the sieve. Choose \(e^2=W/(-7)\) in \(\mathbf F_p\).
Then
\[
\mathcal O/p\mathcal O\simeq\mathbb F_{p^2}\times\mathbb F_{p^2},\qquad z=er,\ -er.
\]
On both factors Frobenius is \(\sigma:(r,z)\mapsto(-r,-z)\).
Coprimality of the norm to \(p\) ensures survival on both.
For an integral matrix the determinant norm is the determinant
on fourfold restriction of scalars, by splitting over the four
embeddings in characteristic zero. Write \(\Pi\) for the product
of all target primes in one group.

\subsection{The 39 words and absolute irreducibility}
Let \(J=\sum_{i=0}^6P_s^i\). Then \(J/7\) is a self-adjoint
idempotent. Thus \(U=JL\) is nondegenerate with dimension constant
on the line by local freeness. At \(s=0\) the block traces give
\[
\sum_{i=0}^6\left(\frac{(\operatorname{tr}P_V^i)^2-\operatorname{tr}P_V^{2i}}2+\operatorname{tr}P_S^i\right)=266=7\cdot38.
\]
Since the target primes exceed 248 this gives dimension 38.
Take \(V\) to consist of these columns of \(J\), with first column \(b_0\):
\begin{verbatim}
0 7 8 18 21 22 23 29 30 31 32 34 35 36 37 38 39 40 41
42 43 46 57 65 67 69 70 71 72 73 74 76 84 92 93 94 95 96
\end{verbatim}
Use \(w_i=X_sP_s^{a_1}X_s\cdots P_s^{a_h}X_s\) for a tuple
\((a_1,\ldots,a_h)\), with \(X_s\) for the empty tuple:
\begin{verbatim}
()  (2)  (3)  (2,-2)  (2,3)
(-2,3)  (3,3)  (3,-3)  (-3,3)  (2,-2,2)
(2,-2,3)  (2,3,3)  (2,-3,3)  (3,2,-2)  (3,-2,2)
(3,-2,3)  (3,3,-2)  (3,3,3)  (3,3,-3)  (3,-3,3)
(-3,3,3)  (2,-2,2,-2)  (2,-2,2,3)  (2,-2,3,-2)  (2,-2,3,3)
(2,-2,-3,3)  (2,3,-2,2)  (2,3,-2,3)  (2,3,3,3)  (2,3,-3,3)
(2,-3,-2,3)  (2,-3,3,-2)  (2,-3,3,3)  (2,-3,-3,3)  (3,2,-2,-3)
(3,-2,2,3)  (3,-2,2,-3)  (3,-2,3,3)  (3,-2,3,-3)
\end{verbatim}
Put \(S_i=w_i+w_i^{-1},\ F_i=V^{\mathsf T}GS_iV\), symmetric
matrices. At the sample clear the least common positive denominator
of all rational coefficients in \(1,r,z,rz\) for each \(F_i\)
separately, and for the cyclic matrix after truncation.
Section~10.5 supplies the following simultaneous nonvanishings.
\begin{enumerate}
\item The first columns of the first 38 cleared matrices form
an invertible \(T\). Thus \(V\) is a basis matrix of \(U\).
Pairing \(JS_i b_0\) with \(V\) gives \(7T\) after corresponding
scaling, so these vectors span \(U\).
\item Solve with the last first column as right-hand side. The
denominators divide the determinant of the fourfold restriction
of \(T\). Negate the solution and append one. Clearing denominators
gives an integral relation matrix \(R=\sum c_i F_i\), whose
first row and column vanish. Delete them and divide out common
integer content across the four components. The remaining matrix
of order 37 is invertible. All removed factors are units modulo
\(\Pi\).
\item The first 248 columns of
\([V,X_sV,P_sX_sV,\ldots,P_s^6X_sV]\) have nonzero determinant.
It follows that \(b_0\) is cyclic on \(L\).
\end{enumerate}
Absorb the individual clearing factors into the coefficients.
The operator \(A_*=J\sum c_iS_i\) on \(U\) has pairing matrix
\(7R\), hence is self-adjoint with kernel spanned by \(b_0\).
A proper geometric submodule \(D\) misses \(b_0\), so \(A_*\)
is bijective on \(JD\). Thus \(b_0\perp JD\), and \(Jb_0=7b_0\)
gives \(b_0\perp D\). Cyclicity forces \(D=0\). This proves
absolute irreducibility at the witness on each reduction branch.

\subsection{Arithmetic proof for the large tables}
Use an integer determinant of order 152 for the restriction of
\(T\). For the cyclic and residual matrices of orders 248 and 37,
take auxiliary primes \(2^{25}<\ell<2^{26}\), \(3\bmod4\), in
decreasing order at which \(-7,W\) are nonzero squares. Extract
the roots by the \((\ell+1)/4\) power and check them. Compute the
four determinants \(D_{\epsilon,\eta}\) for substitutions
\(r\mapsto\epsilon r,\ z\mapsto\eta z\). Recover each coefficient by
\[
d_{ij}\bmod\ell=(4r^iz^j)^{-1}\sum_{\epsilon,\eta=\pm1}\epsilon^i\eta^jD_{\epsilon,\eta},\qquad 0\le i,j\le1.
\]
Multiplying the four values alone would recover only a norm residue.

Let \(h\) be the largest bit length of absolute input coefficients
for an integral matrix of order \(n\), writing \(b(m)\) for bit
length. Entries at every complex embedding have absolute value
less than \(12(1+\lfloor\sqrt{|W|}\rfloor)2^h\).
The determinant expansion and signed sums in characteristic zero
bound the four integer coefficients strictly by \(2^B\), where
\[
B=nh+b\!\left(n!\,[12(1+\lfloor\sqrt{|W|}\rfloor)]^n\right).
\]
Reserve the first five primes and the prime at zero-based index
\(\lfloor\text{count}/2\rfloor\). Combine the others by the
Chinese remainder theorem, with product \(M\). For each matrix
the three columns give the total count, \(b(M)\), and \(B+2\).
Thus \(M>2^{B+1}\), giving unique symmetric reconstruction.
All six reserves agree.
\begin{center}\small\begin{tabular}{ccccccc}\toprule
Group & Cyclic & Bits & Needed & Residual & Bits & Needed\\\midrule
1 & 3669 & 95218 & 91029 & 57604 & 1492199 & 1439798\\
2 & 5018 & 130274 & 124588 & 70801 & 1832530 & 1769701\\
3 & 7885 & 204758 & 196434 & 113122 & 2919463 & 2827742\\
4 & 6883 & 178729 & 171243 & 97345 & 2515010 & 2433301\\
5 & 5127 & 133106 & 127470 & 74136 & 1918460 & 1853085\\
6 & 5236 & 135938 & 130150 & 74793 & 1935319 & 1869506\\
7 & 9333 & 242370 & 232499 & 136918 & 3527684 & 3422607\\
8 & 7260 & 188523 & 180671 & 107147 & 2766497 & 2678353\\
9 & 8659 & 224862 & 215629 & 129247 & 3331819 & 3230835\\
10 & 7974 & 207071 & 198645 & 119282 & 3077119 & 2981733\\
\bottomrule\end{tabular}\end{center}

There is also a check without logarithms. For \(N\) auxiliary rows,
\(M>2^{25(N-6)}\) since six rows are reserved. The minimum of
\(25(N-6)-(B+1)\) in these twenty cases is 153, for the first
residual matrix, where \(N=57604,\ h=38898,\ B+2=1439798\).

\paragraph{From matrices to residues.}
Use components \(1,r,z,rz\), each in row-major order.
The four residue columns correspond to \((r,z),(-r,z),(r,-z),(-r,-z)\).
The height bound guarantees uniqueness conditional on these residues.
The twenty streams contain 1047439 auxiliary-prime rows in all.
Re-elimination from the matrices gives agreement on all four signs
of each row. Pivots, inverses, swap signs and determinant products
use integer modular operations. For an accelerated elimination
reducing the trailing matrix to centred residues every four steps,
reduce pivot rows and multipliers at each step. With \(B_*=2^{25}+1\)
the accumulated absolute value is at most
\[
M_*=4B_*^2+B_*<2^{53}.
\]
Exchanged rows have undergone the same number of steps. The
multiply-subtract operations therefore remain exact at 53 binary
significand bits. A rounded reciprocal and rounded multiplication
give quotient error, after multiplying back by the modulus, at most
\(M_*(2^{-52}+2^{-106})<1.1\). Subtract the nearest multiple.
The remaining integer has magnitude below \(\ell/2+1.1\), hence
at most \(B_*\), closing induction. Ordinary integer reduction
at every step gives the same residue.

\paragraph{From residues to integers.}
Reverse combination with the above reserves and forward combination
reserving the final six rows give identical coefficients. This
checks reconstruction separately from matrix elimination.
A further direct check by integer reduction at each step uses
the first and last row of each matrix for all four sign choices,
giving 160 determinant values in total. As another check, restrict scalars at
the first target prime of each group and at \(1000000007\).
The 40 determinants of orders 992 and 148 agree with the norms.
These sample checks do not enter the height or coverage bounds.

Let \(D_{\rm mod}\) collect all denominators and required nonzero
scalars of the model in \S7, including the removed common factor
and \(A,C\), the reflection norms, divided contents, basis and
form determinants, \(7w_1\), and all clearing factors. Take norms
first for nonrational quantities. Write \(g_0\) for the removed
content of the residual matrix, \(R_{37}\) for the primitive result
and \(C_{248}\) for the cleared cyclic matrix. The gcds of
\[
D_{\rm mod},\quad N(\det T),\quad g_0,\quad N(\det C_{248}),\quad N(\det R_{37})
\]
with \(\Pi\) are \((1,1,1,1,1)\) in every group. Hence all three
tests hold at the same geometric sample at every target prime.
We still need descent.

\subsection{Conjugation directions and the quotient line}
For \(M=\ker c(v)\cap\ker(1+X_S)\cap\ker J_{P,S}\) put
\[
B_0=\operatorname{im}\big((1-X_S)(1+Y_S+Y_S^2)c(v)c(Yv)c(Y^2v)\big).
\]
The three Clifford factors start on odd spinors. The vectors
\(v,Yv,Y^2v\) are mutually orthogonal and singular, so the product
is annihilated by all three. Taking the \(Y\)-sum yields
\(Y_Sa=a,\ c(v)a=c(w)a=0\). Thus \(X_Sa=P_Sa\) gives
\((1-X_S)a=(1-P_S)a\in M\) and \(B_0\subseteq M\).
Intertwining also gives \(c(w)u=0\), and \(X_Sa\) is killed by
both \(c(v),c(w)\).

In a singular half-basis beginning with \(v,w\), every mask of
these spinors contains both initial bits. Adding two weights gives
one in each initial coordinate, so their bracket can only lie
on \(h\), which annihilates them. The two-step law applied in order
to \(a,u,-X_Sa\) is simultaneous conjugation by
\(\exp(s\operatorname{ad}a)\). It fixes \(Y\) and gives
\[
u'=u+(1-X_S)a,\qquad k'h=kh+\tfrac12\big([a,u]-[a,X_Sa]-[u,X_Sa]\big).
\]
The seventh power is preserved, so the new correction is unique.
Scaling the direction by \(\lambda\) scales the correction by
\(\lambda^2\). If \(u\in B_0\), inverse conjugation removes the
linear term, hence also the correction. The undeformed pair
preserves the 120-dimensional exterior square, contradicting
geometric absolute irreducibility proved above. Thus
\[
u+B_0\ne0\qquad\text{in }M/B_0.
\]

The natural space has square determinant and a prime-field
hyperbolic basis, with orientation adjusted by exchanging one pair
if necessary. An oriented basis change lifts geometrically to the
spin group, and the full Clifford intertwiner is unique up to scalar
because wedges and contractions generate all matrix units. The
vacuum normalization therefore gives the projective Frobenius action.

In each augmentation part of \S7 use operator \(R\), form \(G_R\),
columns \(H=(I-R)_{[:,0:3]}\) and
\(A_*'=\sum_{i=1,2,4}(R^i-R^{-i})H\). Since
\[
(A_*')^{\mathsf T}G_RA_*'=7H^{\mathsf T}G_RH,\qquad (A_*')^{\mathsf T}G_RH=-H^{\mathsf T}G_RA_*',
\]
the cross pairing is
\[
(A_*'+rH)^{\mathsf T}G_R(A_*'-rH)=2(A_*')^{\mathsf T}G_RA_*'+2rH^{\mathsf T}G_RA_*'.
\]
Write \(C_*\) for the direct sum of these two matrices of order
three. The first two hyperbolic pairs stay fixed and six exchange
halves, preserving orientation. Normalize the vacuum image to
mask 252. Keep the two low bits, and for high subset
\(I\subseteq\{0,\ldots,5\}\) sum over \(J'\) of the same size,
putting the complement of \(J'\) in the high bits with coefficient
\[
(-1)^{\sum_{j\in J'}j}\det C_*[J',I].
\]
Indeed the high contractions act in decreasing order while lower positions among the six high
bits are still present, and permutation signs give the minor.
Wedge the low bits last. For a common denominator \(N_*\) use
minors of \(N_*C_*\) times \(N_*^{6-|I|}\), scaling everything
by \(N_*^6\).

For this even intertwiner \(L_0\), direct multiplication checks
\(L_0\overline{L_0}\) is a nonzero scalar and
\(L_0\overline D=DL_0\) for \(D=X_S,P_S\), where the bar negates
\(r\). Take columns \(1,2,4,7\) numbered from zero in the map
defining \(B_0\), odd masks ordered by toggling the low bit of even
masks. Denote the matrix by \(D_0\). We only need containment of
its columns in \(B_0\). Put
\[
A_0=[D_0\mid u],\qquad y=L_0\sigma(u),\qquad \sigma(r,z)=(-r,-z).
\]
Clear denominators of each column separately. For each row set
below let \(d\) be the indicated determinant of \(A_0\), and
\(d_j\) the replacement determinant with \(y\) in column \(j\),
temporarily numbering the five columns from one:
\[
(2,4,7,8,11),\qquad (124,122,121,118,117).
\]
In the ambient half-spin space, multiply back in all four components.
Both row sets in every group give
\[
d\,y=\sum_{j=1}^{5}d_j(A_0)_{:,j},\qquad \gcd\big(N(d)N(d_5),\Pi\big)=1.
\]
The first equality tests all 128 rows. The second, together with
the denominator and intertwiner unit tests, gives after rescaling
\(y=D_0c+\alpha u\) with \(\alpha\ne0\). The five rows compute
coefficients only. They need not establish that four columns span
\(B_0\).

In the prime-field basis \(M,B_0\) are defined by rational maps.
The nonzero quotient line is stable. Normalize one nonzero
coordinate to one in a rational quotient basis, making every
coordinate Frobenius-fixed. Lift by linear equations to
\(u_0\in M(\mathbb F_p)\). Scaling and conjugation give existence
of its correction, and uniqueness gives rationality. On this
rational line a geometric point is simultaneously conjugate to
the original witness.

\subsection{One parameter for all tests}
Transport the 38 inputs of \(J\) by the single conjugation at
that point. Then freeze them, allowing geometric coordinates,
and vary only the rational line parameter. The degree of \(J\)
is at most 24. The compressed entries for word \(i\) and its
inverse have degree at most
\[
e_i=48+4\left(h+1+\sum_{j=1}^h|a_j|\right)\le116
\]
Use signed maximal minors of order 38 for the relation on the
39 first columns. At the transported point this gives the previous
relation up to nonzero scale. Coefficient \(i\) costs at most
\(\sum_{j\ne i}e_j\), hence each resulting entry costs at most
\(\sum_j e_j\), without division by parameter polynomials.

The first-column determinant, the residual relation determinant
and the cyclic minor are all nonzero at that geometric point.
Their product is a nonzero polynomial with uniform degree bound
\[
38\cdot116+37\cdot39\cdot116+248\cdot52=184692.
\]
Using the actual tuples and the cyclic columns gives the sharper
three terms
\[
\sum_{i=1}^{38}e_i=3656,\qquad 37\sum_{i=1}^{39}e_i=139416,\qquad \sum_{j=0}^{247}\left(24+4\lfloor j/38\rfloor\right)=8712
\]
and total \(151784\). The maximum individual \(e_i\) in these lists is 112. The sieve uses \(184692\) throughout.
The smallest target is 184859. Even with geometric coefficients
the root count is at most the degree. Thus some prime-field
parameter passes all three tests. The order relations are exact
since a trivial member would force all three trivial by coprimality,
contrary to irreducibility.

Finally apply \cite[Corollary 2, Table 1.1 and its notes, \S5]{ls}
as in \S1. A maximal overgroup would still act absolutely
irreducibly. There is no proper subfield, an equal-field copy
is excluded by order, there is no graph twist, and the exceptional
small characteristics do not occur. The 5-local group has no
factor seven. For the 2-local group take the central involutions
of its normal 2-subgroup together with the identity. A single
character space would contradict bracket preservation and
faithfulness. The permutation action factors faithfully through
the simple quotient. As in \S9.5 its degree divides 248 and
is at least 31, hence is divisible by 31. Transitivity forces
order 31 in the five-dimensional binary projection, which then
has no common fixed vector on the module or its dual. The three
fixed dimensions violate \(3+1+2>5\) in Scott's bound.
Thus the chosen pair generates \(E_8(p)\), proving
Theorem~\ref{ten}.

\section{Conclusion}\label{end}
\begin{proof}[Proof of Theorem~\ref{main}]
In characteristics two and three use \S2. On the fixed space of
the order-seven element the words generate the full matrix algebra
of degree 38. The image and its dual both generate the ambient
module. In characteristic two a pair of traces recovers the
parameter, and in characteristic three one injective trace avoids
both proper subfields and Thompson traces. The bounds start at
exponents 18 and 12 respectively, with direct certificates below
them. The curve argument of \S\S4.4--4.7 independently treats
characteristic three from exponent 257 on.

Suppose \(p\ge5\). For \(q\equiv1\bmod3\) take \(r^2-r+1=0\).
Section 3 gives word trace \(-1+216(1+r)s^3\).
In characteristic seven \(J=(P-I)^6\), with compression dimension
35 and kernel-test rank 34, as against 38 and 37 otherwise. Three
integral samples leave only \(7,19,97\) as bad primes, treated
by the supplementary finite tests and degree bounds. This covers
all powers of seven.

It remains that \(p\equiv2\bmod3\) and \(f\) is odd.
For \(q\ge2^{408}\) use \S\S4.1--4.3 and 4.5--4.7. A curve
through a monomial point comes from 39 root directions and 38
local equations. A kernel-word differential produces an orbit of
84 roots, and two bracket steps generate the module. The degree
and different estimates leave a rational point after exclusions
at infinity, reducible points, proper subfields and finite exceptions.

For smaller \(q\) use the following order.
\begin{enumerate}
\item For \(p=5,11,17,23,29\) use \S\S5.1--5.3. The quadratic
term cancels the bracket error. Below \(2^{18}\) the tests are
individual. Above this threshold the loss is at most \(160032+8\sqrt q\).
\item For the remaining \(p\equiv5\bmod12\), \(p\ge41\).
In \S6.1 negative transpose and negative exchange of the exterior
powers handle Frobenius fixing the fourth root and interchanging
the third roots. Only \(41,53\) remain in the gcd of the two
sample products. Use fourth roots \(9,23\), respectively, and
parameter one. For proper odd extensions \(q\ge41^3\) and
\(59712+4\sqrt q<q\).
\item For \(p\equiv11\bmod12\) first use \S\S5.1--5.3 for
\(47,59,71,83\). Now \(p\ge107\). By reciprocity \(-7\) is a
square precisely for \(p\bmod84\in\{11,23,71\}\). Use the
two distinct seven-blocks of \S\S5.4--5.6. The products of minor
norms have no common target divisor. Extension loss is at most
\(184692+8\sqrt q\).
\item For \(p\bmod84\in\{47,59,83\}\) and a prime-field root of
\(D^4+32D^2+243\) use \S6.2. The two possible squares
\(-16\pm\sqrt{13}\) have square product 243, so one root gives
four distinct roots. If every root fails some test at one parameter,
the three restricted matrices lose at least four ranks in total.
The determinant product is then divisible by \(p^4\). The gcd
at two parameters excludes simultaneous failure. The extension
loss is at most \(80016+4\sqrt q\).
\item For the rootless case with \(q\ge200000000\) use \S7.
The interchange at the unramified zero fibre, where \(F(0)=144\),
selects the twist \(-7\). At good rational fibres require
\(-7F(t)\) a nonzero square. At least \((q-12-11\sqrt q)/2\)
choices before the exceptional-set subtraction suffice against
91140720 exclusions. After a rational linear lift the second
loss is at most \(184692+8\sqrt q\). These successive estimates
do not require the first geometric sample to be rational.
\item Below that bound \S8 leaves only exponents one and three.
Apply Theorem~\ref{cubics} to the eight cubic fields, then
Theorems~\ref{primepoints} and \ref{ten} to the disjoint sets of
prime fields.
\end{enumerate}
Each step supplies all order and generation tests on a single pair.
The groups have trivial centre, which finishes the proof.
\end{proof}

\appendix
\section{Integral words and finite-field inputs}\label{data}
The three lists specify the minors used before reduction in
\S\S3.5, 6.1 and 6.2. A hexadecimal word represents the binary
string obtained by leading with a single 1 and then replacing
\(x,y\) by \(0,1\), respectively. Remove only the leading 1,
retaining subsequent zeros. Read the word as a matrix product,
acting by the rightmost letter first. Thus 1 is the identity.
In each display the five consecutive blocks give, in order,
248 cyclic words, 39 compressed words, 38 pivot rows, 37 input
columns and 37 output rows of the final minor. The last three
blocks are ordinary decimal indices starting at zero. Line breaks
within a block are immaterial. The initial vector in the quartic
case is column zero of the seven-term sum.
\subsection{Sixth-root line}
\begin{verbatim}
1 2 6 a 1a 3a 2a 5a 6a da aa ea 15a 1da 1aa 16a 35a 3aa 36a 55a 75a 5aa 76a 56a d5a
b5a daa b6a d6a 1d5a 155a 1b5a 1daa 15aa 1b6a 1d6a 156a 2d5a 3b5a 2b5a 2daa 35aa
2b6a 2d6a 356a 6d5a 5b5a 6b5a 6daa 55aa 75aa 6b6a 6d6a 756a 556a ad5a ed5a db5a
ab5a eb5a adaa b5aa eb6a ab6a ad6a ed6a b56a 1ad5a 16d5a 15b5a 1ab5a 16b5a 1adaa
1b5aa 16b6a 1ab6a 1ad6a 16d6a 1b56a 2ad5a 3ad5a 36d5a 35b5a 3ab5a 2ab5a 36b5a 3adaa
2adaa 3b5aa 2b5aa 36b6a 3ab6a 2ab6a 3ad6a 2ad6a 36d6a 2b56a 3b56a 6ad5a 5ad5a 56d5a
75b5a 55b5a 5ab5a 76b5a 56b5a 5adaa 6adaa 5b5aa 6b5aa 56b6a 76b6a 5ab6a 5ad6a 6ad6a
56d6a 6b56a 5b56a ead5a dad5a d6d5a b5b5a d5b5a dab5a b6b5a d6b5a dadaa eadaa aadaa
db5aa ab5aa eb5aa d6b6a dab6a dad6a ead6a aad6a d6d6a ab56a eb56a db56a 16ad5a
1dad5a 15ad5a 1d6d5a 156d5a 1b5b5a 1d5b5a 155b5a 1dab5a 15ab5a 1b6b5a 156b5a 1d6b5a
1dadaa 15adaa 16adaa 15b5aa 1ab5aa 16b5aa 1d6b6a 156b6a 15ab6a 1dab6a 15ad6a 1dad6a
16ad6a 156d6a 1d6d6a 1ab56a 16b56a 15b56a 36ad5a 2dad5a 35ad5a 2d6d5a 356d5a 2b5b5a
3b5b5a 2d5b5a 2dab5a 35ab5a 2b6b5a 356b5a 2d6b5a 35adaa 36adaa 35b5aa 3ab5aa 36b5aa
2d6b6a 356b6a 35ab6a 2dab6a 35ad6a 2dad6a 36ad6a 356d6a 2d6d6a 3ab56a 36b56a 35b56a
56ad5a 76ad5a 6dad5a 55ad5a 75ad5a 6d6d5a 756d5a 556d5a 6b5b5a 6d5b5a 6dab5a 75ab5a
55ab5a 6b6b5a 556b5a 756b5a 6d6b5a 55adaa 75adaa 76adaa 56adaa 55b5aa 75b5aa 5ab5aa
56b5aa 76b5aa 6d6b6a 556b6a 756b6a 75ab6a 55ab6a 6dab6a 75ad6a 55ad6a 6dad6a 76ad6a
56ad6a 756d6a 556d6a 6d6d6a 5ab56a 56b56a 76b56a 75b56a 55b56a d6ad5a

2d 2db5b b6b6db 2dad b5ab6b 16d5 5b6b b5b5 15 b5ab56b 2db6ad6b 5b6ad ad6b5 2b6d5b
2d6b6ab5 156d5b6d 56d6b5ab 156b5b5 2ad5b6b 16b6b 2db56b 16b6adb 15b55b6b 16d6d5b
2d5aab6b ab6d5ab ab6d6ad 16b55b6b 2d5adb5b 2daad5ad 16dab6b 156ad6db 5ab5b6ab
b6d5b5ab 2d6b5b5b 2b5b5b6b 5b5b6adb b6b5ad5b ab6b56db

19 0 1 2 3 14 4 5 93 6 10 12 15 16 17 18 22 24 26 28 30 31 32 33 35 41 47 79 84 86
88 90 92 95 97 98 165 167

0 1 2 3 4 5 6 7 8 9 10 11 12 13 14 15 16 17 18 19 20 21 22 26 28 36 38 39 42 46 47
48 51 54 79 101 146

0 1 2 3 4 5 6 10 12 14 15 16 17 19 22 24 26 28 30 31 32 33 35 41 47 79 84 86 88 90
92 93 95 97 98 165 167
\end{verbatim}
\subsection{Gaussian descent}
\begin{verbatim}
1 3 7 b 1b 2b 3b 6b 5b ab eb db 1ab 16b 15b 1db 3ab 36b 35b 5ab 56b 76b 75b 55b dab
d6b b6b b5b d5b 1dab 15ab 156b 1d6b 1b6b 1b5b 1d5b 155b 2dab 35ab 356b 2d6b 2b6b
3b5b 2b5b 2d5b 6dab 55ab 75ab 756b 556b 6d6b 6b6b 5b5b 6b5b 6d5b adab b5ab b56b
ad6b ed6b eb6b ab6b db5b ab5b eb5b ed5b ad5b 1adab 1b5ab 1b56b 1ad6b 16d6b 16b6b
1ab6b 15b5b 1ab5b 16b5b 16d5b 1ad5b 2adab 3adab 2b5ab 3b5ab 3b56b 2b56b 2ad6b 3ad6b
36d6b 36b6b 2ab6b 3ab6b 35b5b 2ab5b 3ab5b 36b5b 36d5b 2ad5b 3ad5b 6adab 5adab 6b5ab
5b5ab 5b56b 6b56b 6ad6b 5ad6b 56d6b 56b6b 76b6b 5ab6b 75b5b 55b5b 5ab5b 56b5b 76b5b
56d5b 6ad5b 5ad5b aadab eadab dadab ab5ab eb5ab db5ab db56b eb56b ab56b ead6b aad6b
dad6b d6d6b d6b6b dab6b b5b5b d5b5b dab5b d6b5b b6b5b d6d5b ead5b dad5b 16adab
1dadab 15adab 1ab5ab 16b5ab 15b5ab 15b56b 16b56b 1ab56b 16ad6b 15ad6b 1dad6b 1d6d6b
156d6b 1d6b6b 156b6b 1dab6b 15ab6b 1b5b5b 155b5b 1d5b5b 1dab5b 15ab5b 1d6b5b 156b5b
1b6b5b 156d5b 1d6d5b 16ad5b 15ad5b 1dad5b 36adab 35adab 2ab5ab 3ab5ab 36b5ab 35b5ab
35b56b 36b56b 3ab56b 36ad6b 35ad6b 2dad6b 2d6d6b 356d6b 2d6b6b 356b6b 2dab6b 35ab6b
2b5b5b 2d5b5b 2dab5b 35ab5b 2d6b5b 356b5b 2b6b5b 356d5b 2d6d5b 36ad5b 35ad5b 2dad5b
76adab 56adab 75adab 55adab 5ab5ab 56b5ab 76b5ab 55b5ab 75b5ab 55b56b 75b56b 76b56b
56b56b 5ab56b 56ad6b 76ad6b 75ad6b 55ad6b 6dad6b 6d6d6b 756d6b 556d6b 6d6b6b 556b6b
756b6b 6dab6b 75ab6b 55ab6b 6b5b5b 6d5b5b 6dab5b 75ab5b 55ab5b 6d6b5b 556b5b 756b5b
6b6b5b 556d5b 756d5b 6d6d5b 76ad5b 56ad5b 75ad5b 55ad5b 6dad5b b6adab

b6ad6dad 5 15ab ad5 5ab56db5 b6db 56d5ad5 2d6daab b5ab ad5b 56d6d5 16b5b5b b6b556b
56d6b 2d6d56d ab6dadb adab6d 5ab6b6d5 16b5b 5b6ad 15ab6db ad6d6b6d 2db5b55b 16d5b6b
56d56b6d 16d6adab b56d6b ab5ab6b 16dad5b6b 2d5b55b 56daad5b adb6ab6d ab6b5b
2d6db5b5b b5ad6b 55adab5 15b5b5ad 56d6d55b adb55b5b

0 63 1 2 3 4 5 6 7 8 9 10 11 12 13 14 15 16 22 23 30 31 38 39 46 47 56 64 71 72 80
81 85 86 91 92 96 97

0 1 2 3 4 5 6 7 8 9 10 11 14 15 16 22 23 24 30 31 38 39 46 47 56 63 64 71 72 80 81
85 86 91 92 96 97

0 1 2 3 4 5 6 7 8 9 10 11 12 13 14 15 22 23 30 31 38 39 46 47 56 63 64 71 72 80 81
85 86 91 92 96 97
\end{verbatim}
\subsection{Quartic descent}
\begin{verbatim}
1 3 7 b 1b 3b 2b 5b 6b db eb ab 15b 1db 16b 1ab 35b 36b 3ab 55b 75b 56b 76b 5ab d5b
b5b d6b b6b dab 155b 1d5b 1b5b 1d6b 156b 1b6b 15ab 1dab 2d5b 2b5b 3b5b 2d6b 356b
2b6b 35ab 2dab 6d5b 6b5b 5b5b 6d6b 556b 756b 6b6b 55ab 75ab 6dab ad5b ed5b eb5b
ab5b db5b ad6b ed6b b56b eb6b ab6b b5ab adab 1ad5b 16d5b 16b5b 1ab5b 15b5b 1ad6b
16d6b 1b56b 16b6b 1ab6b 1b5ab 1adab 2ad5b 3ad5b 36d5b 36b5b 2ab5b 3ab5b 35b5b 3ad6b
2ad6b 36d6b 3b56b 2b56b 36b6b 3ab6b 2ab6b 3b5ab 2b5ab 3adab 2adab 6ad5b 5ad5b 56d5b
76b5b 56b5b 5ab5b 75b5b 55b5b 5ad6b 6ad6b 56d6b 5b56b 6b56b 56b6b 76b6b 5ab6b 5b5ab
6b5ab 5adab 6adab ead5b dad5b d6d5b b6b5b d6b5b dab5b b5b5b d5b5b dad6b ead6b aad6b
d6d6b db56b ab56b eb56b d6b6b dab6b db5ab eb5ab ab5ab dadab eadab aadab 16ad5b
1dad5b 15ad5b 156d5b 1d6d5b 1b6b5b 156b5b 1d6b5b 15ab5b 1dab5b 1b5b5b 1d5b5b 155b5b
1dad6b 15ad6b 16ad6b 1d6d6b 156d6b 15b56b 1ab56b 16b56b 156b6b 1d6b6b 1dab6b 15ab6b
15b5ab 16b5ab 1ab5ab 1dadab 15adab 16adab 36ad5b 2dad5b 35ad5b 356d5b 2d6d5b 2b6b5b
356b5b 2d6b5b 35ab5b 2dab5b 3b5b5b 2b5b5b 2d5b5b 2dad6b 35ad6b 36ad6b 2d6d6b 356d6b
35b56b 3ab56b 36b56b 356b6b 2d6b6b 2dab6b 35ab6b 35b5ab 36b5ab 3ab5ab 35adab 36adab
76ad5b 56ad5b 6dad5b 55ad5b 75ad5b 756d5b 556d5b 6d6d5b 6b6b5b 556b5b 756b5b 6d6b5b
75ab5b 55ab5b 6dab5b 6b5b5b 6d5b5b 6dad6b 75ad6b 55ad6b 76ad6b 56ad6b 6d6d6b 756d6b
556d6b 55b56b 75b56b 5ab56b 76b56b 56b56b 756b6b 556b6b 6d6b6b 6dab6b 55ab6b 75ab6b
75b5ab 55b5ab 56b5ab 76b5ab 5ab5ab 75adab 55adab 76adab 56adab b6ad5b

16d 16b b5 55 b6b 2d5b 2d6d 2d6b b56b 16d6b 5ad6b 5ab5b 56b5b 5ab6b b5b6b 5b56b
5b6b5b 16adb5 56b56b adad5b b6b56b 56adab adad6b 5b5adad 2d56b5b 5ad6b6b 15ab56b
5b6b56d b6dad6d 5b5ab6d 2db56d6d 15adb55b 2dadb56d 16b6b6ab 2dab5b5b 5b6adadb
aad6b5b 2b6b6b5b 2db5ad6b

0 1 2 3 4 5 6 7 8 9 10 11 12 13 14 15 16 17 18 19 20 21 22 24 32 56 63 64 71 72 80
81 82 83 84 85 91 96

1 2 3 4 5 6 7 8 9 10 11 12 13 14 15 16 17 18 19 20 21 24 25 32 56 63 64 71 72 80 81
82 83 84 85 91 96

0 1 2 3 4 5 6 7 9 10 11 12 13 14 15 16 17 18 19 20 21 22 24 32 56 63 64 71 72 80 81
82 83 84 85 91 96
\end{verbatim}
\subsection{The 51 fields of Section 3.6}
Here \(h\) is a base-\(p\) integer with constant coefficient
least significant. The columns \(r,s,\mathrm{trace}\) use the
power encoding of \S3.6. The seed column is zero throughout.
Away from seven take the 39 compressed words of the first list
with \(v=e_{93}\). At seven take the 65 words printed in \S3.6
with \(v=Je_0\). The last index is the extra column of the
relation. Steps count successive simultaneous enlargements by
both generators.
\begin{verbatim}
p f h r s seed rank source last steps trace
5 4 32 105 2 0 38 93 38 23 517
5 6 8 2605 2 0 38 93 38 23 14560
7 1 3 2 1 0 35 0 56 23 3
7 2 11 9 2 0 35 0 56 23 3
7 3 12 58 2 0 35 0 56 23 281
7 4 60 401 2 0 35 0 56 23 2290
7 5 10 2802 2 0 35 0 56 23 3134
7 6 67 19609 2 0 35 0 56 23 34440
11 4 20 2441 2 0 38 93 38 23 1980
13 2 24 29 2 0 38 93 38 23 133
13 3 32 367 2 0 38 93 38 23 1795
13 4 201 4761 2 0 38 93 38 23 25678
17 4 23 13921 2 0 38 93 38 23 4065
19 1 2 4 1 0 38 93 38 23 17
19 2 24 61 2 0 38 93 38 23 278
19 3 34 1144 2 0 38 93 38 23 3479
19 4 42 21721 2 0 38 93 38 23 50275
31 2 38 161 2 0 38 93 38 23 891
31 3 34 4966 2 0 38 93 38 23 9953
37 2 52 229 2 0 38 93 38 23 956
37 3 39 8443 2 0 38 93 38 23 2367
43 2 52 309 2 0 38 93 38 23 506
43 3 63 13252 2 0 38 93 38 23 5131
61 2 68 621 2 0 38 93 38 23 3466
67 2 77 749 2 0 38 93 38 23 3357
73 2 78 889 2 0 38 93 38 23 2189
79 2 83 1041 2 0 38 93 38 23 2921
97 1 5 17 1 0 38 93 38 23 92
97 2 104 1569 2 0 38 93 38 23 8302
103 2 119 1769 2 0 38 93 38 23 7888
109 2 119 1981 2 0 38 93 38 23 8207
127 2 138 2689 2 0 38 93 38 23 1786
139 2 163 3221 2 0 38 93 38 23 3729
151 2 161 3801 2 0 38 93 38 23 11020
157 2 162 4109 2 0 38 93 38 23 9225
163 2 167 4429 2 0 38 93 38 23 17780
181 2 191 5461 2 0 38 93 38 23 23308
193 2 203 6209 2 0 38 93 38 23 5040
199 2 203 6601 2 0 38 93 38 23 9699
211 2 215 7421 2 0 38 93 38 23 471
223 2 252 8289 2 0 38 93 38 23 13614
229 2 236 8741 2 0 38 93 38 23 26985
241 2 255 9681 2 0 38 93 38 23 4974
271 2 278 12241 2 0 38 93 38 23 58005
277 2 288 12789 2 0 38 93 38 23 65929
283 2 292 13349 2 0 38 93 38 23 9459
307 2 314 15709 2 0 38 93 38 23 12954
313 2 323 16329 2 0 38 93 38 23 90580
331 2 340 18261 2 0 38 93 38 23 52781
337 2 352 18929 2 0 38 93 38 23 99228
349 2 362 20301 2 0 38 93 38 23 52069
\end{verbatim}

\section*{Computations and data}
The supplement checks the prime partition, the degree bounds and
selected field data. It includes a verifier for the two stages of
\S10.5, modular elimination and signed reconstruction. The large
matrices and residue streams are separate and have no public
deposit here. The short checks alone do not certify generation.

\section*{AI assistance}
OpenAI Codex assisted with mathematical exploration, proof
development, programming, computational checks and preparation of
the English text.

\end{document}